%% file: even.tex
\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,xcolor,tikz,hyperref}
\usetikzlibrary{patterns}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,pdftitle={The exact spectral gap of the n x n x n Rubik's Cube walk for even n},pdfauthor={Dmitri Poddubny}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\two}{\mathbf 2}
\newcommand{\zero}{\mathbf 0}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\ms}{m^*}
\newcommand{\Lin}{L_{\mathrm{in}}}
\newcommand{\Lout}{L_{\mathrm{out}}}

\title[The exact spectral gap for even $n$]{The exact spectral gap of the $n\times n\times n$ Rubik's Cube walk for even $n$}
\author{Dmitri Poddubny}
\thanks{ORCID: \href{https://orcid.org/0009-0006-5416-1477}{0009-0006-5416-1477}}
\date{Preprint, version 1.1, January 2027}
\subjclass[2020]{Primary 60J10; Secondary 20C30, 60B15, 68V05, 68V15}
\keywords{Rubik's Cube, spectral gap, random walks on groups, symmetric group, computer-assisted proof}

\begin{document}

\begin{abstract}
At each step one of the slices (layers) of the $n\times n\times n$ Rubik's Cube is chosen at random and turned by $90^\circ$, $180^\circ$ or $270^\circ$ with equal probability. We prove that for every even $n$ the spectral gap of this walk is exactly
\[
  \frac{2(5-\sqrt{13})}{9n}=\frac{0.3098\ldots}{n},
\]
as conjectured in \cite{Pod27b}; for $n\ge4$ only the order $1/n$ was known before. The gap measures how fast the walk forgets where it started; the functions that are forgotten most slowly depend on the eight corners alone, so they are the same for all even $n$. The proof has two new ingredients. First, a block of parallel slices glued so that they turn only together destroys no more of any function than its slices do separately, and the cube with such blocks moves its pieces like a smaller cube; this reduces all even $n$ to $n=2$, $n=4$ and one family of representations for $n=6$. Second, that family is settled by averaging the estimates from two different gluings. The remaining finite problems are bounds for eigenvalues of explicit matrices. They are proved by computer, in exact arithmetic or with proved bounds for the rounding errors, and four steps of the argument are formalized in Lean. For $n=2$ we find the gap for every probability of a half turn. For odd $n$ we improve the constant in the lower bound for the gap from $2/63$ to $0.087$; the exact value for odd $n$, $2/(9(n-1))$, was proved after the first version of this paper \cite{Pod27d}.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Results}
Let $n\ge2$. The $n\times n\times n$ cube is fixed in space. A \emph{slice} is a layer of the cube that can be turned; the outer faces are slices too (Figure~\ref{fig:cube}). There are $N$ slices, where $N=3n$ for even $n$ and $N=3(n-1)$ for odd $n$ (the three middle slices of an odd cube stay fixed). Let $G_n$ be the group generated by the quarter turns $g_s$ of the slices $s$, acting on the $6n^2$ stickers, which we regard as distinct; in particular, centre pieces of the same colour can be told apart. One step of the walk chooses a slice uniformly, and then one of its three turns uniformly. Let $\gap_n$ be $1$ minus the second largest eigenvalue of the transition operator on $\ell^2(G_n)$. Let $E_s$ be the average over the four positions of the slice $s$; it is the orthogonal projection onto the functions that do not change when $s$ is turned. The transition operator is $\frac1N\sum_s\frac13(g_s+g_s^2+g_s^3)=1-\frac4{3N}L$, where
\[
  E_s=\tfrac14(1+g_s+g_s^2+g_s^3),\qquad L=\sum_s(1-E_s).
\]
Hence
\[
  \gap_n=\frac{4\,m(n)}{3N},
\]
where $m(n)$ is the smallest nonzero eigenvalue of $L$ on $\ell^2(G_n)$. All eigenvalues of the transition operator are at least $-\frac13$, so $\gap_n$ is also the gap for absolute values. The gap says how fast the walk forgets where it started: for every function on the cube, the difference between its expected value after $k$ steps and its average over all states shrinks, in mean square over the starting state, at least like $(1-\gap_n)^k$. Put
\[
  \ms=\frac{5-\sqrt{13}}2=0.697224\ldots
\]

\begin{theorem}\label{thm:even}
For every even $n\ge2$ we have $m(n)=\ms$. Equivalently, $\gap_n=\dfrac{2(5-\sqrt{13})}{9n}$.
\end{theorem}

Here $m(n)$ does not depend on $n$: the size of the cube enters $\gap_n$ only through the number $N=3n$ of slices. The relaxation time $1/\gap_n$ is $3.227\ldots n$ steps: in this time the slowest function shrinks by a factor of about $e$. It is not the number of turns needed to scramble the cube (Section~\ref{sec:related}).

\begin{figure}[ht]
\centering
\input{fig_e1.tex}
\caption{The $6\times6\times6$ cube. Left: the three slices on one side $a$, of the depths $1,2,3$; with the three slices on the opposite side $\bar a$ they are the six slices of one axis. Right: one face, with the kind of each piece: corner (c), wing of depth $2$ or $3$ ($w_2$, $w_3$; a \emph{wing} is an edge piece of an even cube) and centre $(i,j)$. The eight centres of the depths $2$ and $3$ are of two kinds, $(2,3)$ and $(3,2)$, which are mirror images of each other; no turn takes one to the other. For $n=2M$ there are $1+(M-1)+(M-1)^2$ kinds of pieces.}\label{fig:cube}
\end{figure}

The upper bound $m(n)\le\ms$ is easy \cite[Proposition~1.3(a)]{Pod27b}. Only the six outer slices move corners, so on functions of the corners $L$ is the same operator for all even $n$, and for $n=2$ its smallest nonzero eigenvalue is $\ms$ (Proposition~\ref{prop:corners}). For example, choose four corner pieces. There is an eigenfunction for $\ms$ that depends only on the set of the four places where these pieces are and on the parity of the permutation of the corners. So the theorem says that no function on the cube decays more slowly than this one. The same value holds for the cube with ordinary colours: its walk is a quotient of ours, and the colours show where each corner is.

For odd $n$ the conjecture of \cite{Pod27b} is $m(n)=\frac12$. This is smaller than $\ms$, because an odd cube has middle edges, and the value $\frac12$ is attained by a function of a single middle edge. It was known for $n=3$ \cite{Qu26,Pod27}; for $n\ge5$ it was proved in \cite{Pod27d} after the first version of this paper (Section~\ref{sec:odd}).

For the $2\times2\times2$ cube the method gives the gap for every probability $h$ of a half turn. Here a slice is turned by $180^\circ$ with probability $h$, and by $90^\circ$ or $270^\circ$ with probability $(1-h)/2$ each.

\begin{theorem}\label{thm:two}
Let $\gap_2(h)$ be the spectral gap of this walk. For $0\le h<1$ let
\[
  \gamma_B(h)=\frac{3-2h-\sqrt{8h^2-12h+5}}6,\qquad \gamma_A(h)=1-\frac{x(h)}{12},
\]
where $x(h)$ is the largest root of $x^3-20hx^2+(128h-80)x+576h^3-576h^2+768h-192$. Then $\gap_2(h)=\min\{\gamma_A(h),\gamma_B(h)\}$. In particular $\gap_2(0)=(3-\sqrt5)/6=0.1273\ldots$ and $\gap_2(1/3)=(5-\sqrt{13})/9=0.1549\ldots$ The largest gap, $0.1578\ldots$, is reached at $h=0.3062\ldots$
\end{theorem}
Figure~\ref{fig:two} shows both functions. $\gamma_A$ comes from the functions of the corners described after Theorem~\ref{thm:even}, which give the gap for all even $n$ at $h=\frac13$, and $\gamma_B$ from functions that also see how the corners are twisted (the representations $(2^4|-|-)$ and $(6|1|1)$ of Section~\ref{sec:two}). For $h=1$ the parity of the corners does not change, and the gap is $0$. For $h=0$ the walk is periodic; our gap refers to the second largest eigenvalue and not to the second largest absolute value.

\begin{figure}[ht]
\centering
\input{fig_e6.tex}
\caption{The spectral gap of the $2\times2\times2$ cube (thick line) as a function of the probability $h$ of a half turn. It is the smaller one of $\gamma_A$ and $\gamma_B$. Equal probabilities for the three turns, $h=\frac13$, give a gap within $2\%$ of the best one.}\label{fig:two}
\end{figure}

For odd $n$ we improve the constant of \cite{Pod27b}; the exact value was obtained later in \cite{Pod27d}, in a proof that starts from Section~\ref{sec:all}.

\begin{theorem}\label{thm:all}
For every odd $n\ge3$ we have $m(n)\ge0.1972$. Hence $\gap_n\ge0.087/n$ for all $n\ge2$.
\end{theorem}
In \cite{Pod27b} the bound was $m(n)\ge\frac1{14}=0.0714\ldots$

\subsection{The idea in words}
\emph{What has to be shown.} Think of a function $f$ on the states of the cube, with mean zero, as something that can be read off a scrambled cube, for example the place of one particular piece. Turn a slice $s$ by $0^\circ$, $90^\circ$, $180^\circ$ or $270^\circ$ with equal probability. Then $f$ is blurred: it is replaced by its average $E_sf$. (In the walk itself the slice always moves. This changes only the scale, by the factor $\frac43$ above.) Add up, over all slices, the fraction of $\|f\|^2$ that is destroyed in this way. We call this sum the \emph{loss} of $f$; it is $\langle f,Lf\rangle/\|f\|^2$. Theorem~\ref{thm:even} says that on a cube with even $n$ the loss is never smaller than $\ms=0.697\ldots$ A function may involve all kinds of pieces at once, and there are about $n^2/4$ of them, so for large $n$ a direct computation is out of reach.

\emph{Gluing} (Figure~\ref{fig:glue}). Lock some parallel slices together, so that they can only turn as one block, by the product $g=g_1\cdots g_k$ of their quarter turns. Parallel slices commute, and for commuting turns
\[
  (1-E(g_1))+\dots+(1-E(g_k))\ \ge\ 1-E(g),
\]
where $E(g)$ is the average over the four powers of $g$ (Lemma~\ref{lem:glue}): what the block destroys, its slices destroy as well. So every function loses at least as much on the original cube as on the glued cube, and a lower bound for the loss on the glued cube is a lower bound for the original one. (The loss is a sum over the slices and not an average; this is why we work with $L$ and $m(n)$ and not with $\gap_n$.) The glued cube is not a new object. Divide the depths into two classes, with depth $1$ in the first, and on each side lock the slices of each class into one block. These twelve blocks move every kind of pieces of the large cube exactly as the twelve slices of the $4\times4\times4$ cube move its corner stickers, its wings or its centres (Lemma~\ref{lem:small}). Three classes give the $6\times6\times6$ cube in the same way. The slices of a block need not be adjacent.

\begin{figure}[ht]
\centering
\input{fig_e2.tex}
\caption{Gluing. The depths are divided into two classes, and the slices of one class on one side turn only together. The numbers are the classes; thick lines separate different blocks. (a) $n=6$ with the depths $2$ and $3$ glued: a $4\times4\times4$ cube with thick inner slices. (b) Depth $3$ glued to depth $1$: the blocks are no longer solid, but every piece is still moved exactly like a corner sticker (C), a wing (W) or a centre (Z) of the $4\times4\times4$ cube (c), according to the classes of its two depths.}\label{fig:glue}
\end{figure}

The price is that a bound for the $4\times4\times4$ cube says nothing about functions that no block changes; we call them \emph{invisible} to the gluing. The classes can be chosen freely, and for every type of function but one some choice leaves nothing invisible (Proposition~\ref{prop:reduce}). The exception is a family of functions in which two kinds of centres that are mirror images of each other, such as $(2,3)$ and $(3,2)$ in Figure~\ref{fig:cube}, enter in the same way.

\emph{Two gluings} (Figure~\ref{fig:twoglue}). For this family we first glue down to the $6\times6\times6$ cube, which has exactly one such pair, and then pass to the $4\times4\times4$ cube in two different ways. The slice of depth $2$ is locked either to the slice of depth $3$ on the same side, or to the slice of depth $3$ on the opposite side, turned in the same direction in space. Each of the two gluings gives the bound of the $4\times4\times4$ cube, which on this family is at least $0.72$, except on its own invisible functions, and these are different for the two gluings. The average of the two estimates leaves only about half of this bound on an invisible function, which is not enough. But a gluing also throws something away, namely the difference between the two sides of the inequality above. On the invisible functions this difference can be controlled by a few numbers that are computed from characters of $S_{24}$, and it makes up for the missing half (Proposition~\ref{prop:B}).

\begin{figure}[ht]
\centering
\input{fig_e3.tex}
\caption{The six layers of one axis of the $6\times6\times6$ cube, with their depths, and the two gluings of Section~\ref{sec:mirror}. In both of them the two locked slices turn in the same direction in space, and the result acts as a $4\times4\times4$ cube.}\label{fig:twoglue}
\end{figure}

\emph{The $4\times4\times4$ cube} (Figure~\ref{fig:four} in Section~\ref{sec:four}). Its outer slices move the corners and wings as the faces of the $3\times3\times3$ cube move the corners and edge stickers, and they only rotate the centres in groups of four. Its inner slices move the centres as the faces of the $3\times3\times3$ cube move the edge stickers, and they only rotate the wings in groups of four. So the operator is a sum of two parts, and each of them is an operator of the $3\times3\times3$ cube in which every face turn is multiplied by a fourth root of unity; the root records how the same slice rotates its four pieces of the other kind. In the generic case one part is at least about $\frac12$ and the other at least $\frac3{14}$, and $\frac12+\frac3{14}>\ms$. The exceptions are functions that are invisible to one of the two parts. They are explicit, and their interaction with the other part can be computed.

\subsection{What is proved by computer}\label{sec:comp}
The finite problems are bounds for eigenvalues of explicit Hermitian matrices, and inequalities between rational numbers. Table~\ref{tab:comp} in Appendix~\ref{app:cert} lists all of them. A statement marked ``computer, exact arithmetic'' is checked with integers or fractions. A statement marked ``computer'' rests on floating-point computations with a proved bound for the rounding error. Matrix bounds are proved by Cholesky factorizations or, for very large matrices, by certificates of the kind developed in \cite{Pod27}. We use every certified bound with an extra margin of $3\cdot10^{-5}$, and the proved errors are much smaller (Appendix~\ref{app:round}).

The matrices were treated by two programs. Ours was written with the AI model Claude, as were the proofs (see the section on AI tools at the end). The second one was written by a different AI model from a statement of the claim, contains its own factorization routines and records a proved error for each matrix. Where both programs treated the same matrices, the proof rests on the second one, and our own program is the confirmation; the table says so for each statement. For two matrices, of order $11{,}220$ and $10{,}120$, the proof rests on our program, and the second computation is only numerical. The proofs have been refereed by AI models but not yet by a human specialist.

\subsection{What is verified in Lean}\label{sec:lean}
Four parts of the proof, in which a logical mistake would be easy to overlook, are formalized in Lean~4 with Mathlib.
\begin{itemize}
\item Lemma~\ref{lem:glue} for any number of commuting unitary operators of order four.
\item Lemma~\ref{lem:small}: a block of parallel slices acts on frames as a slice of the glued cube; the same for the second gluing of Section~\ref{sec:mirror}.
\item The criterion \eqref{eq:K} with the polynomials \eqref{eq:p}, for sectors with one and with two vectors, without inverse matrices: the moment inequalities imply $L\ge x$.
\item The inequalities of Proposition~\ref{prop:B} for all shapes and sectors in a stored list. The values of the characters of $S_{24}$ and the coefficients of the moments are input data, computed by our programs.
\end{itemize}
The formal proofs use no axioms beyond the standard ones of Lean. They are conditional statements: the representation theory that connects these parts, the proof that the list is complete, the case analysis for $n=4$ and the bounds for matrices are not formalized.

\subsection{Related work}\label{sec:related}
For $n=3$ the gap $1/9$ was found by Qu \cite{Qu26} and independently in \cite{Pod27}. The order $1/n$ of $\gap_n$ was proved in \cite{LeanRepo}; the constants were improved in \cite{Pod27b}, which also contains the conjecture. Hough \cite{Hough26} proved cutoff for quarter turns of all slices, and Long \cite{Long27} for uniform turns of all slices of the cube with ordinary colours, both at a time of order $n^2/\log n$, while $1/\gap_n$ is of order $n$. So for large $n$ one should not expect the gap to determine the mixing time.

\subsection{Organisation}
Section~\ref{sec:setup} fixes the notation and collects what we need about the $3\times3\times3$ cube. Section~\ref{sec:glue} contains the gluing argument and reduces Theorem~\ref{thm:even} to the $4\times4\times4$ cube and to one family of representations of the $6\times6\times6$ cube. It uses little more than Section~\ref{sec:orbits} and can be read first. Section~\ref{sec:four} treats the $4\times4\times4$ cube, Section~\ref{sec:corners} the representations with nontrivial corners and one-dimensional wings, which include the $2\times2\times2$ cube, and Section~\ref{sec:mirror} the remaining family. Figure~\ref{fig:map} shows how these parts depend on each other and which of them rest on a computer. Sections~\ref{sec:two} and~\ref{sec:all} prove Theorems~\ref{thm:two} and~\ref{thm:all} and are independent of each other. The appendices describe the certificates (\ref{app:cert}) and the rounding errors (\ref{app:round}) and contain the proof of Proposition~\ref{prop:A} (\ref{app:A}) and the details of Section~\ref{sec:case4} (\ref{app:iv}).

\begin{figure}[ht]
\centering
\input{fig_e5.tex}
\caption{The proof of Theorem~\ref{thm:even}. An arrow means ``is used for''. White: proved by hand. Light grey: exact rational arithmetic, except for the shape $(22,2)$ in Sections~\ref{sec:case2} and~\ref{sec:case3}. Dark grey: floating-point arithmetic with proved bounds for the rounding errors, for Proposition~\ref{prop:corners} with two exact cases. Dashed: from the literature. L: partly formalized in Lean.}\label{fig:map}
\end{figure}

\section{Pieces and representations}\label{sec:setup}

\subsection{Orbits}\label{sec:orbits}
Let $n=2M$ be even. The slices have depths $1,\dots,M$: the outer slices have depth $1$. There are six slices of each depth, one on each side of the cube. An \emph{orbit} of pieces is the set of all places to which the turns can carry a piece. We denote the sides by $a\in\{x^+,x^-,y^+,y^-,z^+,z^-\}$, the opposite side by $\bar a$, and the quarter turn of the slice at side $a$ and depth $d$, clockwise as seen from side $a$, by $s_{d,a}$. So $g_s=s_{d,a}$ for the slice $s$ at side $a$ of depth $d$; we also write ``the slice'' for its quarter turn. The orbits of pieces are
\begin{itemize}
\item the $8$ corners;
\item for each $j\ge2$, the $24$ \emph{wings} of depth $j$;
\item for each pair $i,j\ge2$, the $24$ \emph{centres} $(i,j)$.
\end{itemize}
A sticker of a wing or centre can be described by a \emph{frame}: a right-handed triple $(f,g,h)$ of mutually orthogonal sides, where $f$ is the side that carries the sticker, $g$ is the side from which its depth is $i$, and $h$ the side from which its depth is $j$; for wings $i=1$. A wing has two stickers; exactly one of them gives a right-handed triple with the depths in this order, and turns preserve this property, so we describe the wing by this sticker. For centres with $i=j$ the order of $g$ and $h$ is determined by the orientation. For $i\ne j$ the $48$ centres with these depths form two orbits, $(i,j)$ and $(j,i)$, which are mirror images of each other. There are $24$ frames, and the rotation group $O$ of the cube acts on them simply transitively. The slice at side $a$ and depth $d$ rotates exactly those frames in which a side of depth $d$ equals $a$; here $f$ has depth $1$, $g$ has depth $i$ and $h$ has depth $j$.

The space $\ell^2(G_n)$ is an orthogonal sum of irreducible representations of $G_n$, and $L$ acts in each of them. So we have to bound $L$ from below in every irreducible representation other than the trivial one. For operators we write $A\ge c$ if $\langle v|A|v\rangle\ge c\|v\|^2$ for all $v$ in the space in question, where $\langle v|A|w\rangle$ is the inner product of $v$ and $Aw$; $|v\rangle\langle v|$ is the projection onto the line of a unit vector $v$.

Every $g_s$ acts on corners by an element of $\Z_3\wr S_8$, and on each other orbit by a permutation in $S_{24}$. So $G_n$ is a subgroup of $\Z_3\wr S_8$ times a power of $S_{24}$, and every irreducible representation of $G_n$ occurs in the restriction of some
\begin{equation}\label{eq:V}
  V=\kappa\otimes\bigotimes_j\lambda_j\otimes\bigotimes_{i,j}\mu_{ij}
\end{equation}
with irreducible $\kappa$ of $\Z_3\wr S_8$ and $\lambda_j,\mu_{ij}$ of $S_{24}$. The restriction need not be irreducible, and it may contain invariant vectors. Theorem~\ref{thm:even} follows if $L\ge\ms$ on the orthogonal complement of the $G_n$-invariant vectors of every such $V$. We label $\kappa$ by three partitions of total size $8$ and representations of $S_{24}$ by partitions of $24$, which we also call \emph{shapes}; $\nu'$ is the transposed partition.

If $V$ is one-dimensional and not trivial on $G_n$, then at some depth one slice, and hence all six (they are conjugate under rotations of the cube, which normalize $G_n$ and preserve the character), act by $-1$, and $L\ge6$. So from now on some factor of $V$ is not one-dimensional.

\subsection{Cyclic groups of order four}
For a unitary operator $g$ with $g^4=1$ let $E(g)=\frac14(1+g+g^2+g^3)$ be the projection onto the vectors fixed by $g$; so $E_s=E(g_s)$. Let $\rho$ be a unitary representation of a group that contains six elements $F_1,\dots,F_6$ with $F_k^4=1$; they need not commute. For $\chi\in\Z_4^6$ we write
\[
  L^\chi(\rho)=\sum_{k=1}^6\bigl(1-E(i^{\chi_k}\rho(F_k))\bigr).
\]
This operator appears when $F_k$ also acts on another space by the scalar $i^{\chi_k}$. We order the sides as $x^+,x^-,y^+,y^-,z^+,z^-$ and put $\two=(2,2,2,2,2,2)$. Let $N(\chi)$ be the number of nonzero entries of $\chi$. We call $\chi$ \emph{paired} if $\chi_{\bar a}=\chi_a$ for all sides $a$, and \emph{antipaired} if $\chi_{\bar a}=\chi_a+2$ for all $a$.

\subsection{The edge group}\label{sec:edge}
Let $H=\Z_2\wr S_{12}$ be the group of all permutations and flips of the $12$ edges of the $3\times3\times3$ cube, and let $F_a\in H$ be the quarter turns of its six faces. They generate the subgroup $H_0$ of total flip $0$. The $24$ edge stickers form $12$ pairs, and $H$ is the group of all permutations of the stickers that map pairs to pairs. In this way $H\subset S_{24}$, and a representation of $S_{24}$ can be restricted to $H$. Irreducible representations of $H$ are pairs $(\alpha|\beta)$ with $|\alpha|+|\beta|=12$. On $H_0$, $(\alpha|\beta)$ and $(\beta|\alpha)$ are isomorphic, so statements about the operators $L^\chi$ hold for both or for none, and we name only one of them. The one-dimensional representations of $H_0$ are the trivial one, $(12|-)$, and the sign, $(1^{12}|-)$, where every face acts by $-1$. On a one-dimensional representation $L^\chi$ is a number, namely $N(\chi)$ for the trivial one, and $N(\chi+\two)$ for the sign. Since every face is an odd permutation of the twelve edges,
\begin{equation}\label{eq:shift}
  L^{\chi}(\alpha'|\beta')\cong L^{\chi+\two}(\alpha|\beta).
\end{equation}

The following bounds for the edges of the $3\times3\times3$ cube are the numerical input of Sections~\ref{sec:four}, \ref{sec:mirror} and~\ref{sec:all}. On a first reading only (T1) is needed.

\begin{proposition}[computer]\label{prop:edge}
Let $(\alpha|\beta)$ be an irreducible representation of $H$ of dimension larger than one.
\begin{enumerate}
\item[(T1)] $L^\chi(\alpha|\beta)\ge0.622$ for all $\chi$, with two exceptions: $(11|1)$ for $\chi=\zero$ and for the six $\chi$ with one entry $2$ and five entries $0$, and $(1^{11}|1)$ for these $\chi$ shifted by $\two$. In the exceptions the bound is $0.4999$.
\item[(T1$'$)] $L^\chi(\alpha|\beta)\ge0.698$ for $\chi\in\{\zero,\two\}$, with the same exceptions.
\item[(T2)] For $\chi=(a,a,b,b,c,c)$, $\chi\ne\zero,\two$, we say that $\chi$ is of the class of $\chi_0$ if $\chi$ or $\chi+\two$ is $\chi_0$ up to the symmetries of the cube. The bound is $0.785$ for the class of $(0,0,0,0,1,1)$, $0.7121$ for the class of $(0,0,0,0,2,2)$, and $0.737$ for all other $\chi$. For the constituents of $(20,2,2)$, $(12,12)$, $(18,6)$ and their transposes, restricted to $H$, the bound $0.737$ improves to $0.805$.
\item[(T2$^-$)] For $\chi=(a,a+2,b,b+2,c,c+2)$ with $j$ odd numbers among $a,b,c$ the bounds are $0.622$, $0.6587$, $0.7611$, $0.8611$ for $j=0,1,2,3$.
\item[(T3)] For the constituents of $(22,2)$ restricted to $H$ the bound is $0.6339$ for all $\chi$, and $0.7015$ for paired $\chi$. For $(22,2)$, $(20,4)$, $(20,2,2)$ and some constituents of $(18,6)$, $(18,4,2)$, $(12,12)$ a table of separate bounds, one for each constituent and each class of paired $\chi$, is part of the certificates (the files \texttt{small\_levels.txt} and \texttt{small\_levels\_2022.txt}). For the first three shapes it contains the bound $0.9629$ for $\chi=(0,0,0,0,1,1)$, and for $(22,2)$ and $(20,4)$ bounds of at least $1.2$ for all paired $\chi$ with $N(\chi)\ge4$.
\end{enumerate}
\end{proposition}
In the exceptions the smallest eigenvalue is exactly $\frac12$; we do not need this. The transposes appear in (T2) because every element of $H_0$ is an even permutation of the $24$ stickers, so that $\lambda$ and $\lambda'$ agree on $H_0$. We shall also use the following theorem for the whole $3\times3\times3$ cube.

\begin{theorem}[\cite{Qu26,Pod27}]\label{thm:three}
$\sum_F(1-E_F)\ge\frac12$ on the orthogonal complement of the invariant vectors in every unitary representation of $G_3$.
\end{theorem}

\begin{lemma}[doubling]\label{lem:double}
Let $V$ be an irreducible unitary representation of $G_3$ and $\psi\in\Z_4^6$. Then $L^\psi(V)\ge\frac14(1-1/\dim V)$.
\end{lemma}
\begin{proof}
Let $v\in V$ be a unit vector and, for a face $F$, let $p_k$ be the squared length of its component with $F=i^k$, so $\sum_kp_k=1$. For $w=v\otimes\bar v\in V\otimes\bar V$ we have $\langle w|E_F|w\rangle=\sum_kp_k^2$, and $1-\sum_kp_k^2\le1-p_{-\psi_F}^2\le2(1-p_{-\psi_F})$. Summing over the faces, $\langle w|L^\zero|w\rangle\le2\langle v|L^\psi|v\rangle$. The invariant vectors of $V\otimes\bar V$ form a line, and the squared overlap of $w$ with it is $1/\dim V$. By Theorem~\ref{thm:three}, $\langle w|L^\zero|w\rangle\ge\frac12(1-1/\dim V)$.
\end{proof}

We need two perfect subgroups of $G_3$. Let $K=\Z_3^7\rtimes A_8$ be the group of even permutations of the corners with total twist $0$, and $H_0'$ the group of even permutations of the edges with total flip $0$. Both are perfect: $A_8$ and $A_{12}$ are perfect, and the commutators of $3$-cycles with twists (flips) contain all differences of two basis vectors, which generate the twists (flips) of total $0$. Since $G_3$ is the subgroup of $(\Z_3^7\rtimes S_8)\times H_0$ in which both permutations have the same parity, it contains $K\times1$ and $1\times H_0'$.

\begin{lemma}\label{lem:seven}
Let $\kappa$ be an irreducible representation of $\Z_3\wr S_8$ with $\dim\kappa>1$ and $\rho$ a representation of $H$. Then every irreducible constituent $W$ of $\kappa\otimes\rho$ restricted to $G_3$ has $\dim W\ge7$, and $L^\psi(\kappa\otimes\rho)\ge\frac14(1-\frac17)=\frac3{14}$ for all $\psi$.
\end{lemma}
\begin{proof}
The quotient of $\Z_3\wr S_8$ by $K$ is abelian, so an irreducible representation with a $K$-invariant vector is one-dimensional. Hence $\kappa\otimes\rho$ has no vector that is invariant under $K\times1$, and $W$ contains a nontrivial irreducible representation of $K$. If $\Z_3^7$ acts on it nontrivially, a nontrivial character of $\Z_3^7$ occurs. The characters are the vectors of $\Z_3^8$ modulo constant vectors; each class has one representative with sum $0$, and here it is not constant. Its orbit under $A_8$ has at least $8$ elements, so the dimension is at least $8$. If $\Z_3^7$ acts trivially, we have a nontrivial representation of $A_8$, and its dimension is at least $7$. Now use Lemma~\ref{lem:double}.
\end{proof}

\section{Gluing slices}\label{sec:glue}

\begin{lemma}[gluing]\label{lem:glue}
Let $g_1,\dots,g_k$ be commuting unitary operators with $g_i^4=1$, $\epsilon_i\in\{1,-1\}$, $g=\prod g_i^{\epsilon_i}$, and let $E_i$, $E$ be the projections onto the vectors fixed by $g_i$, $g$. Then $\sum_i(1-E_i)\ge1-E$.
\end{lemma}
\begin{proof}
The $E_i$ commute, so $\sum_i(1-E_i)\ge1-\prod_iE_i$, as one sees in a common eigenbasis. A vector fixed by all $g_i$ is fixed by $g$, so $\prod_iE_i\le E$.
\end{proof}
In particular $\langle f,Lf\rangle$ can only decrease for every $f$ if parallel slices are glued.

\subsection{The glued cube}
Let $\cl:\{1,\dots,M\}\to\{1,2\}$ be a map with $\cl(1)=1$ that takes the value $2$; $\cl(d)$ is the class of the depth $d$. For a side $a$ and $t\in\{1,2\}$ let $s^{\cl}_{t,a}$ be the product of all $s_{d,a}$ with $\cl(d)=t$; these slices are parallel, so they commute. Let $L^{\cl}=\sum_{t,a}(1-E(s^{\cl}_{t,a}))$. By Lemma~\ref{lem:glue}, $L\ge L^{\cl}$.

\begin{lemma}\label{lem:small}
The elements $s^{\cl}_{t,a}$ act on the corners as the slices of depth $t$ of the $4\times4\times4$ cube. On the orbit $(i,j)$ (wings for $i=1$) they act as these slices do on the corner stickers if $\cl(i)=\cl(j)=1$, on the wings if $\cl(i)\ne \cl(j)$, and on the centres if $\cl(i)=\cl(j)=2$. The same holds with three classes and the $6\times6\times6$ cube.
\end{lemma}
For example, let $n=6$ and glue depth $3$ to depth $1$, so that $\cl=(1,2,1)$ (Figure~\ref{fig:glue}(b)). Then the wings of depth $3$ and the centres $(3,3)$ move like corner stickers, the wings of depth $2$ and the centres $(2,3)$, $(3,2)$ like wings, and the centres $(2,2)$ like centres.
\begin{proof}
The slice at side $a$ and depth $d$ multiplies from the left by the rotation $r_a\in O$ all frames $(f,g,h)$ in which a side of depth $d$ equals $a$. The three sides have the depths $1,i,j$. So the product over all $d$ with $\cl(d)=t$ rotates the frames in which a side whose depth lies in the class $t$ equals $a$. This depends only on the classes $(1,\cl(i),\cl(j))$ of the three sides. For the classes $(1,1,1)$, $(1,1,2)$ and $(1,2,2)$ these are the corner stickers, the wings and the centres of the $4\times4\times4$ cube. For the classes $(1,2,1)$ the map $(f,g,h)\mapsto(h,f,g)$ takes frames to frames, commutes with the slices, and gives the classes $(1,1,2)$.
\end{proof}

So $V$ becomes a representation of $G_4$. Its parts on the corners, wings and centres are tensor products of some of the factors of \eqref{eq:V}, and they are reducible in general. This does not matter: if $m(4)=\ms$, then $L^{\cl}\ge\ms$ on the complement of the invariant vectors in \emph{every} unitary representation of $G_4$. So $L\ge\ms$ holds on $V$ if $V$ contains no $G_4$-invariant vector.

\begin{proposition}\label{prop:reduce}
Let $n\ge4$ be even and assume $m(4)=\ms$. Let $V$ be as in \eqref{eq:V}, not one-dimensional. Then $L\ge\ms$ on $V$, except possibly if $\kappa$ and all $\mu_{ii}$ are one-dimensional and there are depths $k\ne l$ such that $\mu_{kl}$ is not one-dimensional and $\mu_{lk}\in\{\mu_{kl},\mu_{kl}'\}$.
\end{proposition}
\begin{proof}
We first show that $G_4$ contains $K\times A_{24}\times A_{24}$. The projections of $G_4$ to corners, wings and centres are $\Z_3^7\rtimes S_8$, $S_{24}$ and $S_{24}$; this is known \cite{LeanRepo}, and a program confirms the orders. Their commutator subgroups $K$, $A_{24}$, $A_{24}$ are perfect, so the commutator subgroup $G_4'$ projects onto these three groups. The only nontrivial simple quotients are $A_8$ for $K$ and $A_{24}$ for the other two. By Goursat's lemma $G_4'$ is the full product unless it projects to the graph of an isomorphism $\theta$ between the two groups $A_{24}$. Then $\theta$ is the conjugation with an element of $S_{24}$, and we may assume $\theta=1$ after renaming the centres. For $(y,z)$ in the projection of $G_4$, $y$ and $z$ act on the graph by conjugation, so $y^{-1}z$ centralizes $A_{24}$ and $y=z$. But an inner slice is one $4$-cycle on the wings and two $4$-cycles on the centres, so $y\ne z$, a contradiction.

An irreducible representation of $\Z_3\wr S_8$ of dimension larger than one has no $K$-invariant vector, as we saw in the proof of Lemma~\ref{lem:seven}. In the same way an irreducible representation of $S_{24}$ of dimension larger than one has no $A_{24}$-invariant vector. By Lemma~\ref{lem:small}, $V$ has no $G_4$-invariant vector in the following cases.
\begin{enumerate}
\item $\dim\kappa>1$. Take $\cl=(1,2,\dots,2)$; then only $\kappa$ sits on the corners.
\item $\dim\mu_{ii}>1$ for some $i$. Take $\cl(i)=2$ and $\cl=1$ elsewhere; then only $\mu_{ii}$ sits on the centres.
\item $\kappa$ and all $\mu_{ij}$ are one-dimensional. Then some $\lambda_j$ is not. Take $\cl(j)=2$ and $\cl=1$ elsewhere; then the wings of the small cube carry $\lambda_j$ and one-dimensional representations.
\item $\kappa$ and all $\mu_{ii}$ are one-dimensional and $\dim\mu_{kl}>1$ with $k\ne l$. Take $\cl(k)=\cl(l)=2$ and $\cl=1$ elsewhere; then the centres carry $\mu_{kl}\otimes\mu_{lk}$ up to signs. This contains an $A_{24}$-invariant vector only if $\mu_{lk}$ is $\mu_{kl}$ or $\mu_{kl}'$.\qedhere
\end{enumerate}
\end{proof}

\section{The \texorpdfstring{$4\times4\times4$}{4x4x4} cube}\label{sec:four}

\begin{theorem}\label{thm:four}
$m(4)=\ms$.
\end{theorem}

Let $V=\kappa\otimes\lambda\otimes\mu$ with corners $\kappa$, wings $\lambda$ and centres $\mu$, and $L=\Lout+\Lin$, the sums over the slices of depths $1$ and $2$.

\begin{figure}[ht]
\centering
\input{fig_e4.tex}
\caption{The $4\times4\times4$ cube and the $3\times3\times3$ cube. An inner slice of the $4\times4\times4$ cube (left, shaded) moves eight centres and four wings. It permutes the $24$ centres exactly as a face of the $3\times3\times3$ cube (right, shaded) permutes the $24$ edge stickers; equal numbers correspond to each other, and number $4$ is on the hidden bottom side. The four wings are turned in one $4$-cycle. For the outer slices the roles are exchanged.}\label{fig:four}
\end{figure}

\emph{Inner slices.} They do not move corners. On the wings they are six disjoint $4$-cycles. On the centres they act like the six faces of the $3\times3\times3$ cube on its $24$ edge stickers. Let $P^\lambda_\chi$ be the projection of $\lambda$ onto the vectors on which the six $4$-cycles act by $i^{\chi_1},\dots,i^{\chi_6}$. Then
\begin{equation}\label{eq:in}
  \Lin=\sum_{\chi}L^\chi(\mu|_H)\otimes P_\chi^\lambda .
\end{equation}

\emph{Outer slices.} On the centres they are six disjoint $4$-cycles. On corners and wings they act like the faces of the $3\times3\times3$ cube on corners and edge stickers. With the analogous projections $P_\psi^\mu$,
\begin{equation}\label{eq:out}
  \Lout=\sum_\psi L^\psi(\kappa\otimes\lambda|_H)\otimes P_\psi^\mu .
\end{equation}

\emph{Symmetries.} Every slice is an odd permutation of the corners if and only if it is an odd permutation of the centres. So $(\kappa,\lambda,\mu)$ and $(\kappa\otimes\sgn,\lambda,\mu')$ give isomorphic representations of $G_4$. If $\kappa$ is trivial, exchanging wings and centres exchanges outer and inner slices. Note that $P_\psi^{\mu'}$ corresponds to $P_{\psi+\two}^\mu$.

\emph{Plan of the proof.} By (T1), $\Lin\ge0.4999$ on every constituent of $\mu|_H$ of dimension larger than one. So $\Lin$ can only be small on vectors of $\mu$ that span a one-dimensional representation of $H_0$; there it is a number and may vanish. Lemma~\ref{lem:lines} lists the shapes that contain such a \emph{line}. The same holds for $\Lout$ and $\lambda$ if $\kappa$ is one-dimensional, while for $\dim\kappa>1$ we have $\Lout\ge\frac3{14}$ without exception (Lemma~\ref{lem:seven}). So the proof splits according to which of $\lambda$ and $\mu$ contain lines; see Table~\ref{tab:cases}. If neither does, the two bounds are added. Otherwise we must show that the vectors on which one of the two operators vanishes are not small for the other one. The tools are Lemma~\ref{lem:schur} and the weights $p_\psi(\mu)$ of a line in the joint eigenspaces of the six slices of the other kind. The shape $(22,2)$ comes closest to $\ms$, because its line has the largest weight, $p_\zero=\frac{19}{88}$, at $\psi=\zero$; it is treated separately in each case. Proposition~\ref{prop:corner}, which is used in Sections~\ref{sec:case2} and~\ref{sec:case4}, is stated in Section~\ref{sec:ncorner} and does not depend on the rest of this section.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{llll}
\toprule
 & $\dim\mu=1$ & $\mu$ without a line & $\mu$ with a line\\
\midrule
$\dim\kappa>1$, $\dim\lambda=1$ & Prop.~\ref{prop:corners} & Prop.~\ref{prop:corners} & Prop.~\ref{prop:corners}\\
$\dim\kappa>1$, $\dim\lambda>1$ & \ref{sec:case4} & \ref{sec:case1} & \ref{sec:case2}\\
$\dim\kappa=1$, $\dim\lambda=1$ & $\dim V=1$, \ref{sec:orbits} & \ref{sec:case4}* & \ref{sec:case4}*\\
$\dim\kappa=1$, $\lambda$ without a line & \ref{sec:case4} & \ref{sec:case1} & \ref{sec:case2}\\
$\dim\kappa=1$, $\lambda$ with a line & \ref{sec:case4} & \ref{sec:case2}* & \ref{sec:case3}\\
\bottomrule
\end{tabular}
\medskip
\caption{The cases in the proof of Theorem~\ref{thm:four} and the sections that treat them. ``With a line'' and ``without a line'' include that the dimension is larger than one. A star means: after exchanging wings and centres.}\label{tab:cases}
\end{table}

\subsection{Lines on which \texorpdfstring{$H_0$}{H0} acts by a character}\label{sec:lines}
Let $\mu\ne(24),(1^{24})$ be a shape. On a one-dimensional representation of $H_0$ the operator $L^\chi$ is a number, as we saw in Section~\ref{sec:edge}; these representations are the places where $\Lin$ and $\Lout$ can vanish. We write $\Omega$ for a unit vector in $\mu$ that spans a trivial representation of $H_0$, and $\Omega^-$ for one that spans the sign representation. These are the only one-dimensional constituents of $\mu|_{H_0}$.

\begin{lemma}[lists of shapes by computer, exact arithmetic]\label{lem:lines}
The following hold for $\mu$, and in the same way for $\lambda$ and the projections $P^\lambda_\chi$.
\begin{enumerate}
\item $\mu$ contains one line $\Omega$ if all rows of $\mu$ are even, one if all columns of $\mu$ are even, and no other. There are $141$ shapes with a line $\Omega$; $11$ of them have both properties, and there the two lines span a plane.
\item $\mu$ contains $\Omega^-$ exactly for $30$ shapes, and once. These are the shapes with Frobenius coordinates $(d_1,d_2,\ldots\,|\,d_1-1,d_2-1,\ldots)$, $d_1>d_2>\cdots>0$, $\sum d_i=12$, and their transposes. None of them is among the shapes in (1).
\item $P_\psi^\mu\Omega=0$ unless $\psi$ is paired.
\item $\|P_\psi^\mu\Omega^-\|^2=\frac1{64}$ if $\psi$ is antipaired, and $P_\psi^\mu\Omega^-=0$ otherwise.
\item No shape in (1) contains $(11|1)$. Exactly seven of the shapes with even rows, which we call \emph{special}, and their transposes contain $(1^{11}|1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1), (2) $H$ is the stabilizer of a perfect matching of the $24$ letters. $H_0$ has index two in it, so a line $\Omega$ is a line on which $H$ acts trivially or by the total flip, which is the restriction of the sign of $S_{24}$. A line $\Omega^-$ corresponds in the same way to the sign of the permutation of the $12$ pairs. The Frobenius characteristics of the induced representations are $h_{12}[h_2]$ and $e_{12}[h_2]$ and their images under transposition; they are the sums of the Schur functions of the shapes with even rows and of the shapes $(d|d-1)$ \cite[I.5, Ex.~5 and~9; I.8, Ex.~6]{Mac95}. (5) follows with $e_2\,h_{11}[h_2]$, its analogues and the Pieri rule; the lists are computed by a program.

(3), (4) For an axis with the sides $a,\bar a$ let $z_a$ be the product of the slice at $a$ and the inverse of the slice at $\bar a$; both turn in the same direction in space. So $z_a$ maps pairs to pairs: $z_a\in H_0$. On the pairs it is one $4$-cycle, so $z_a\Omega=\Omega$ and $z_a\Omega^-=-\Omega^-$. On the range of $P_\psi$ it acts by $i^{\psi_a-\psi_{\bar a}}$. This proves (3) and the second half of (4). Let $Z$ be the group generated by the three $z_a$, of order $64$, and let $g$ be a product of powers of the six slices that is not in $Z$. We claim $\langle\Omega^-|g|\Omega^-\rangle=0$. Modulo $Z$ we may assume that $g$ is a product of powers $k_a\in\{0,1,2,3\}$ of one slice for each axis. Draw the matching and its image under $g$ as a graph on the $24$ letters. On the $8$ letters that belong to an axis, this graph consists of four double edges if $k_a=0$, of one cycle with $4$ edges of each matching if $k_a$ is odd, and of two cycles with $2$ edges of each matching if $k_a=2$. So for $g\notin Z$ there is a cycle with an even number $2r$ of edges of each matching. Let $s$ be a reflection of it that fixes two edges of the first matching. It acts on the edges of the first matching with $r-1$ transpositions and on those of the second with $r$ transpositions. Hence $s\in H\cap gHg^{-1}$, and $s$ acts on $\Omega^-$ and on $g\Omega^-$ by opposite signs. (If the character of $H$ also contains the total flip, this adds the same factor for both, the sign of $s$ in $S_{24}$.) So the two vectors are orthogonal. Now $\|P_\psi\Omega^-\|^2=4^{-6}\sum_gi^{-\psi\cdot g}\langle\Omega^-|g|\Omega^-\rangle$ is a sum over the $64$ elements of $Z$, and it is $\frac1{64}$ if $\psi$ is antipaired.
\end{proof}

The numbers $\langle\Omega|g|\Omega'\rangle$ are values of spherical functions of $(S_{24},H)$, zonal ones if $\Omega=\Omega'$ and mixed ones for two lines in a plane. They are rational up to the square root of one common factor in the mixed case, and a program computes them exactly from the eigenvalue equations for the class sums of transpositions and $3$-cycles. So the weights
\[
  p_\psi(\mu)=\tr\bigl(T_\mu P_\psi^\mu T_\mu\bigr),
\]
where $T_\mu$ is the projection onto the span of the lines in (1) or (2), are known. For $\mu=(22,2)$, where $\Omega$ is the indicator function of the matching up to lower terms, $p_0=\frac{19}{88}$, and $p_\psi=\frac{23}{264}$ for the nine paired $\psi$ with $N(\psi)=2$; moreover $P_\psi^{(22,2)}=0$ if $N(\psi)>2$.

On $\Omega$ we have $L^\chi=N(\chi)$, on $\Omega^-$ we have $L^\chi=N(\chi+\two)$. So each line contributes zeros to $\Lin$: with $\sigma=\zero$ for $\Omega$ and $\sigma=\two$ for $\Omega^-$ they form the range of $T_\mu\otimes P^\lambda_\sigma$, which is the kernel of $\Lin$. If $\mu$ contains no such line, $\Lin\ge0.4999$ by (T1). The same holds for $\Lout$ and $\lambda$ if $\kappa$ is trivial.

\subsection{No lines}\label{sec:case1}
Suppose that $\mu$ contains no line and is not one-dimensional, and that either $\dim\kappa>1$, or $\lambda$ contains no line and is not one-dimensional. Then $\Lin\ge0.4999$, and $\Lout\ge\frac3{14}$ by Lemma~\ref{lem:seven} or $\Lout\ge0.4999$ by (T1). So $L\ge0.4999+\frac3{14}>\ms$.

\subsection{Lines on one side}\label{sec:case2}
Now let $\mu$ contain a line, $\dim\mu>1$, and let either $\dim\kappa>1$, or $\lambda$ contain no line and $\dim\lambda>1$. By the symmetries this covers all cases in which exactly one side has lines. Let $\Pi=T_\mu\otimes P_\sigma^\lambda$ be the projection onto the kernel of $\Lin$. Then $\Lin\ge c(1-\Pi)$ with $c=0.622$, or $c=0.4999$ if $\mu$ contains $(1^{11}|1)$ or $(11|1)$; for shapes with $\Omega^-$ we always use $c=0.4999$. Also $\Lout\ge\ell=\frac3{14}$, as in Section~\ref{sec:case1}.

\begin{lemma}\label{lem:schur}
Let $A\ge\ell$ be self-adjoint, $\Pi$ a projection, $c>0$ and $x<\ell+c$. Then $A+c(1-\Pi)\ge x$ if $\|\Pi f(A)\Pi\|\le1$ with $f(t)=c/(c+t-x)$.
\end{lemma}
\begin{proof}
$A+c-x>0$, and $A+c-x\ge c\Pi$ is equivalent to $\|\Pi\,c(A+c-x)^{-1}\Pi\|\le1$.
\end{proof}
We apply the lemma with $A=\Lout$ and $x=0.69722437$, which is slightly larger than $\ms$. Let $S=6-\Lout=\sum_FE_F$ and let $w$ be a unit vector in $\kappa\otimes\lambda$. On the centres the outer slices commute. Expanding,
\[
  \langle\Omega\otimes w|S^k|\Omega\otimes w\rangle=4^{-k}\sum_{\text{words}}\omega(t)\,\langle w|\text{word}|w\rangle ,\qquad \omega(t)=\Bigl\langle\Omega\Big|\prod_Fg_F^{t_F}\Big|\Omega\Bigr\rangle,
\]
where a word is a product of $k$ powers $F_1^{e_1}\cdots F_k^{e_k}$ and $t_F$ is the sum of the exponents that belong to $F$. So the moment is at most $4^{-k}\sum_{\text{words}}|\omega(t)|=\sum_\psi\tilde p_\psi(6-N(\psi))^k$, where $\tilde p$ is the Fourier transform of $|\omega|$ on $\Z_4^6$. Let $q(s)=\sum a_ks^k$ be a polynomial with $a_k\ge0$ for $k\ge1$ and $q(s)\ge f(6-s)$ on $[0,6-\ell]$. Then
\begin{equation}\label{eq:mom}
  \langle\Omega\otimes w|f(\Lout)|\Omega\otimes w\rangle\le\sum_\psi\tilde p_\psi\,q(6-N(\psi)).
\end{equation}
If $\Omega$ spans a plane with the orthonormal basis $\Omega_1,\Omega_2$ from Lemma~\ref{lem:lines}(1), we bound the two diagonal entries in the same way. In the entry with $\Omega_1$ and $\Omega_2$ the constant term drops out, and the others are bounded with the absolute values of the mixed spherical function. The norm of the $2\times2$ matrix of these bounds replaces the right-hand side of \eqref{eq:mom}.

\begin{proposition}[computer, exact arithmetic]\label{prop:moment}
Let $x=0.69722437$, $\ell=\frac3{14}$ and $c$ as above. For every shape $\mu\ne(24),(22,2)$ with even rows there is a polynomial $q$ for which the right-hand side of \eqref{eq:mom} is less than $1$; the largest value is $0.986$, for $(20,4)$. For $\Omega^-$ it is $0.883$. For the $11$ planes the norm is at most $0.956$.
\end{proposition}
Transposed shapes give the same numbers, because outer slices act on the centres as odd permutations and $|\omega|$ does not change.

\emph{The shape $(22,2)$} needs more information, because for it we get only the bound $1.0094$ in \eqref{eq:mom}. By the symmetries it represents $(2^2,1^{20})$ too; now $\kappa$ may also be $\sgn$.

Let $\dim\kappa=1$. Let $g(\psi)$ be a lower bound for $L^\psi$ on all representations of $H$ that occur in $\kappa\otimes\lambda$. By \eqref{eq:in} and \eqref{eq:out},
\begin{equation}\label{eq:M}
  L\ge\sum_\chi M_\chi\otimes P_\chi^\lambda,\qquad M_\chi=L^\chi(\mu|_H)+\sum_\psi g(\psi)P_\psi^\mu .
\end{equation}
For $\chi\ne\zero$ we have $L^\chi\ge0.6339$ by (T3), and $L^\chi=N(\chi)\ge1$ on $\Omega$, so $M_\chi\ge0.6339+0.4999$. $M_\zero$ is a matrix of order $252$. With $g=0.785$ or $0.7121$ for paired $\psi$ with $N(\psi)=2$, depending on the nonzero entry being odd or $2$, and $g=0.4999$ for all other $\psi$, its smallest eigenvalue is $0.69787>\ms$. This is the closest case of the whole proof. It is decided in exact arithmetic: even if all numbers $g(\psi)$ are lowered by $3\cdot10^{-5}$, $M_\zero>0.6978$ (Appendix~\ref{app:round}).

Let $\dim\kappa>1$. $\Omega$ has components only for $\psi=\zero$ and the nine paired $\psi$ with $N(\psi)=2$. For $\psi=\zero$ we have $\Lout\ge0.4999$ by Theorem~\ref{thm:three}, for the others $\Lout\ge0.35$ by Proposition~\ref{prop:corner}. We take a separate polynomial $q_{j}(s)=\sum_na_{jn}s^n$ for each class $j(\psi)\in\{0,\text{odd},2\}$, with $q_j(s)\ge f(6-s)$ on the interval that belongs to the class. Here the coefficients may have both signs. Let $S_\psi=6-L^\psi(\kappa\otimes\lambda)$. For paired $\psi$ the factor $i^{\psi\cdot t}$ of a word depends only on the sums of $t$ over the two faces of each axis, $\bar t\in\Z_4^3$. For each word we collect the terms of all $\psi$ \emph{before} we take absolute values, and get
\[
  \langle\Omega\otimes w|f(\Lout)|\Omega\otimes w\rangle\le\sum_\psi p_\psi\langle w|q_{j(\psi)}(S_\psi)|w\rangle\le\sum_\psi p_\psi a_{j(\psi),0}+\sum_{n\ge1}\sum_{\bar t}W_n(\bar t)\Bigl|\sum_\psi p_\psi a_{j(\psi),n}i^{\psi\cdot\bar t}\Bigr|,
\]
where $W_n(\bar t)\ge0$ is $4^{-n}$ times the number of words of length $n$ with the sums $\bar t$. The right-hand side is a finite sum; its value is $0.9920<1$.

\subsection{Lines on both sides}\label{sec:case3}
Let $\dim\kappa=1$, and let $\lambda$ and $\mu$ contain lines and not be one-dimensional. We first exclude the shape $(22,2)$ and its transpose on both sides, and we take $\kappa$ trivial, which is possible by the symmetries; so $\lambda$ and $\mu$ run over all shapes in Lemma~\ref{lem:lines}(1), (2), transposed ones included. Let $\sigma_\mu,\sigma_\lambda\in\{\zero,\two\}$ be the types of the lines. $\Lin$ vanishes on the range of $T_\mu\otimes P^\lambda_{\sigma_\mu}$ and $\Lout$ on the range of $P^\mu_{\sigma_\lambda}\otimes T_\lambda$.

\emph{Lower bounds for the two sides.} We choose numbers $c_\mu,c_\lambda>0$ and functions $\hat g_\mu,\hat g_\lambda$ on $\Z_4^6$ such that
\[
  L^\chi(\mu|_H)+c_\mu[\chi=\sigma_\mu]\,T_\mu\ge\hat g_\mu(\chi),\qquad L^\psi(\lambda|_H)+c_\lambda[\psi=\sigma_\lambda]\,T_\lambda\ge\hat g_\lambda(\psi),
\]
$\hat g_\mu(\sigma_\mu)=c_\mu$ and $\hat g_\lambda(\sigma_\lambda)=c_\lambda$. Here $[\chi=\sigma]$ is $1$ if $\chi=\sigma$ and $0$ otherwise. On the lines this requires $\hat g_\mu(\chi)\le N(\chi+\sigma_\mu)$ for $\chi\ne\sigma_\mu$, and the same for $\lambda$; on the other constituents the numbers are read off from Proposition~\ref{prop:edge}: for $\lambda$ with $\Omega$ the value at $0$ is $0.698$ by (T1$'$) and Lemma~\ref{lem:lines}(5), the value at $\two$ is $0.698$ or, for the special shapes, $0.4999$, the values at other paired $\psi$ are those of (T2), and $0.4999$ is used at all other $\psi$; for $(22,2)$ and $(20,4)$ the table in (T3) is used at the paired $\psi$. If the other shape contains $\Omega^-$, then $p_\psi\ne0$ only for antipaired $\psi$, and there we use (T2$^-$), which holds for all shapes. For $\lambda$ with $\Omega^-$ we use $0.4999$ at $0$ and $\two$, (T2) at the other paired $\psi$ and (T2$^-$) at antipaired $\psi$.

\emph{The criterion.} It follows that
\begin{equation}\label{eq:BD}
  L\ge B_0-D,\quad B_0=\sum_\psi\hat g_\lambda(\psi)P^\mu_\psi+\sum_\chi\hat g_\mu(\chi)P_\chi^\lambda ,\quad D=c_\mu T_\mu\otimes P^\lambda_{\sigma_\mu}+c_\lambda P^\mu_{\sigma_\lambda}\otimes T_\lambda.
\end{equation}
Let $B_0>x$. Writing $D=\mathcal V\mathcal V^*$, where $\mathcal V$ maps the orthogonal sum of the two ranges to $V$, we see that $B_0-D\ge x$ if and only if $\|\mathcal V^*(B_0-x)^{-1}\mathcal V\|\le1$. $B_0$ is diagonal in $(\psi,\chi)$. So the norm is at most that of the matrix $\bigl(\begin{smallmatrix}A&r\\r&B\end{smallmatrix}\bigr)$ with
\[
  A=\Bigl\|\sum_\psi\frac{c_\mu}{c_\mu+\hat g_\lambda(\psi)-x}\,T_\mu P_\psi^\mu T_\mu\Bigr\|,\qquad r=\frac{\sqrt{c_\mu c_\lambda}}{c_\mu+c_\lambda-x}\,\bigl\|T_\mu P^\mu_{\sigma_\lambda}\bigr\|\,\bigl\|P^\lambda_{\sigma_\mu}T_\lambda\bigr\|,
\]
and $B$ defined like $A$ with the two sides exchanged. If there is only one line, $A$ is the number $\sum_\psi p_\psi(\mu)\,c_\mu/(c_\mu+\hat g_\lambda(\psi)-x)$. For a plane the off-diagonal entry of $T_\mu P_\psi T_\mu$ has the sum $0$ over $\psi$, so we may subtract a constant from the weights before we take absolute values. In $r$ we use $\|T_\mu P_\psi^\mu\|^2\le p_\psi(\mu)$. If one of the lines is $\Omega^-$, then $r=0$ by Lemma~\ref{lem:lines}(3), (4), because $\zero$ and $\two$ are paired and not antipaired; then $A\le1$ and $B\le1$ are two separate conditions.

\begin{proposition}[computer, exact arithmetic]\label{prop:both}
Let $x=0.6972254$. For all $75^2$ pairs of shapes with even rows other than $(24)$ and $(22,2)$, and for the transposes of one or both of them, the norm is at most $0.9973$. If one of the lines is $\Omega^-$, then $A,B\le0.994$.
\end{proposition}

\emph{Pairs with $(22,2)$.} By the symmetries let $\mu=(22,2)$, $\kappa\in\{1,\sgn\}$. Put $\sigma_\kappa=\zero$ for $\kappa=1$ and $\sigma_\kappa=\two$ for $\kappa=\sgn$. Then $\Lout$ vanishes on the range of $P^\mu_{\sigma_\lambda+\sigma_\kappa}\otimes T_\lambda$.
\begin{itemize}
\item If $\sigma_\lambda+\sigma_\kappa=\two$, this space is $0$, since $P_\two^{(22,2)}=0$. On $T_\lambda$ we have $L^\psi=N(\psi+\two)\ge4$ for all $\psi$ with $P_\psi^{(22,2)}\ne0$. So the argument with $M_\zero$ in Section~\ref{sec:case2} applies.
\item If $\sigma_\lambda+\sigma_\kappa=\zero$, then, with $c$ in place of the zero and the same notation as above,
\[
  L\ge\sum_\chi M_\chi\otimes P_\chi^\lambda-c\,P_0^\mu\otimes T_\lambda ,\qquad M_\chi=L^\chi(\mu|_H)+\sum_\psi\hat g_\lambda(\psi)P_\psi^\mu .
\]
As before, $L\ge x$ if all $M_\chi>x$ and $\bigl\|\sum_\chi r(\chi)T_\lambda P_\chi^\lambda T_\lambda\bigr\|\le1$, where $r(\chi)=c\,\|P_0^\mu(M_\chi-x)^{-1}P_0^\mu\|$. For $\sigma_\lambda=\zero$ we have $T_\lambda P_\chi^\lambda\ne0$ only for paired $\chi$, and we compute $r(\chi)$ from the matrices $M_\chi$ of order $252$; the largest norm is $0.6660$. For $\sigma_\lambda=\two$ only antipaired $\chi$ matter, and the scalar bound $r(\chi)\le c/(c+\hat g_\mu(\chi)-x)$ with $\hat g_\mu(\chi)$ from (T2$^-$) gives $0.981$.
\end{itemize}

\subsection{One orbit}\label{sec:case4}
Now $\lambda$ or $\mu$ is one-dimensional. If $\dim\kappa>1$ and $\lambda$ is one-dimensional, $V$ is settled for all even $n$ by Proposition~\ref{prop:corners}. Otherwise the symmetries allow us to take $\mu=(24)$ and $\dim\lambda>1$. Then $\Lin=\sum_\chi N(\chi)P_\chi^\lambda$ and $\Lout=L^\zero(\kappa\otimes\lambda|_H)$, which for $\kappa=\sgn$ is $L^\two(\lambda|_H)$.

Let $P_0=P_0^\lambda$. Then $L\ge(1-P_0)+\Lout$. We use Lemma~\ref{lem:schur} with $c=1$, so $f(t)=1/(1+t-x)$, which is convex. Let $w$ be a unit vector in the range of $P_0$ and let $m_0$ be its squared overlap with the kernel of $\Lout$. Let $\ell$ be a number with $\Lout\ge\ell$ on the part of the smallest $\Lout$-invariant subspace containing $w$ that is orthogonal to the kernel. Replacing $f$ on $[\ell,6]$ by its chord, we see that $\langle w|f(\Lout)|w\rangle\le1$ if
\begin{equation}\label{eq:X}
  \langle w|\Lout|w\rangle\ge X(\ell,m_0):=(1-m_0)X',\qquad X'=\ell+(6-\ell)\,\frac{f(\ell)-\tau}{f(\ell)-f(6)},\quad\tau=\frac{1-m_0f(0)}{1-m_0};
\end{equation}
$X'$ is the point at which the chord has the value $\tau$. With $x=0.697225$ we have for example $X(0.4999,0)=1.7436$, $X(0.55,0)=1.4779$, $X(0.59,0)=1.2658$ and $X(0.622,0)=1.0961$ (rounded). So we need an upper bound for $\Lambda=\|P_0\sum_FE_FP_0\|$, because $\langle w|\Lout|w\rangle\ge6-\Lambda$. This is done in Appendix~\ref{app:iv}.

\subsection{Nontrivial corners}\label{sec:ncorner}
\begin{proposition}[computer]\label{prop:corner}
Let $\dim\kappa>1$ and let $\rho$ be an irreducible representation of $H$.
\begin{enumerate}
\item $L^\psi(\kappa\otimes\rho)\ge0.35$ for $\psi=(0,0,0,0,k,k)$, $k=1,2,3$.
\item $L^\zero(\kappa\otimes\rho)\ge0.55$, and $L^\zero(\kappa\otimes\rho)\ge0.59$ if $\rho$ occurs in $(22,2)|_H$.
\end{enumerate}
\end{proposition}
The proof averages over the eight corners of the cube and uses all $160\cdot588$ pairs $(\kappa,\rho)$, where $\kappa$ runs over classes under permutations of its three partitions. Each face contains four corners, so $L^\psi=\frac14\sum_vL_v$, where $v$ runs over the corners and $L_v$ is the sum over the three faces that meet at $v$. Three such faces move only $7$ corners and $9$ edges, so we need bounds for the $128{,}700$ irreducible representations $C\otimes E$ of $(\Z_3\wr S_7)\times(\Z_2\wr S_9)$, of dimension up to $1{,}505{,}280$; up to symmetry there are $6{,}546$. See Appendix~\ref{app:cert}. With this proposition and Appendix~\ref{app:iv} the proof of Theorem~\ref{thm:four} is complete.

\section{Corners and centres}\label{sec:corners}
We need the following proposition for $n=2$ and for $n=4$.

\begin{proposition}[computer, two cases in exact arithmetic]\label{prop:corners}
Let $n$ be even, let all $\lambda_j$ be one-dimensional and $\dim\kappa>1$. Then $L\ge\ms$.
\end{proposition}
\begin{proof}
Keep only the outer slices. On every orbit of centres they are six disjoint $4$-cycles, so they act on all centres together by characters, and $L\ge\min_\psi L^\psi(\kappa)$, where now $L^\psi$ is formed with the six faces of the $2\times2\times2$ cube (a sign on the wings does not matter, because an outer slice is an even permutation of the wings). So it is enough to show $L^\psi(\kappa)\ge\ms$ for all $\kappa$ with $\dim\kappa>1$ and all $\psi$. These are $35{,}200$ pairs; $35{,}138$ of them follow from three faces at a corner, where the matrices have order at most $560$, and $60$ from a factorization of the matrix of $L^\psi(\kappa)$ itself. We call such matrices of the operator on the whole representation \emph{direct matrices}. In the last two there is equality: $\kappa=(2^4|-|-)$ with $\psi=\zero$, and its transpose with $\psi=\two$. Both matrices have order $14$ and, computed with fractions, the characteristic polynomial
\[
  (x^2-5x+3)(x-3)^3(x-\tfrac72)^2(x-4)^3(x-\tfrac92)^2(x-6)^2,
\]
whose smallest root is $\ms$.
\end{proof}
For $n=2$ there are only corners, so this also proves $m(2)=\ms$.

\section{Mirror pairs of centres}\label{sec:mirror}

It remains to prove $L\ge0.697225>\ms$ on the exceptional family of Proposition~\ref{prop:reduce}. Let $k\ne l$ be the two depths. Glue all depths other than $k$ and $l$ to depth $1$, and send $k$, $l$ to two further classes $2$ and $3$. By Lemma~\ref{lem:small} we obtain a representation of $G_6$. Its part on the centres $(2,3)$ and $(3,2)$ is $\mu_{kl}\otimes\mu_{lk}$, and its parts on the centres $(2,2)$ and $(3,3)$ are the one-dimensional $\mu_{kk}$ and $\mu_{ll}$. Its parts on the corners and on the two orbits of wings can be large: for example, $\mu_{ij}$ with $i,j\notin\{k,l\}$ now acts on the corner stickers. We decompose these three parts into irreducible representations. On a summand with a corner factor of dimension larger than one, Proposition~\ref{prop:reduce} for $n=6$ gives $L\ge\ms$ (first case in its proof). So we may assume that $n=6$ and
\[
  V=(\text{one-dimensional})\otimes B\otimes A,\qquad B=\lambda_2\otimes\lambda_3,\quad A=\nu\otimes\tilde\nu,\quad\tilde\nu\in\{\nu,\nu'\},
\]
where $\nu$ with $\dim\nu>1$ sits on the centres $(2,3)$, $\tilde\nu$ on the centres $(3,2)$, $\kappa,\mu_{22},\mu_{33}$ are one-dimensional, and $\lambda_2,\lambda_3$ are arbitrary.

\subsection{Two gluings}
(See Figure~\ref{fig:twoglue}.) In the \emph{first gluing} the slices $s_{2,a}$ and $s_{3,a}$ turn together. In the \emph{second gluing} $s_{2,a}$ turns together with $s_{3,\bar a}^{-1}$, the slice of depth $3$ on the opposite side, in the same direction in space. For both we write
\[
  L=L^{(i)}+D_i,\qquad i=1,2,
\]
where $D_i\ge0$ by Lemma~\ref{lem:glue}, $L^{(i)}$ is the operator of a $4\times4\times4$ cube and
\begin{align*}
  D_1&=\sum_a\bigl[(1-E(s_{2,a}))+(1-E(s_{3,a}))-(1-E(s_{2,a}s_{3,a}))\bigr],\\
  D_2&=\sum_a\bigl[(1-E(s_{2,a}))+(1-E(s_{3,\bar a}))-(1-E(s_{2,a}s_{3,\bar a}^{-1}))\bigr].
\end{align*}
For the second gluing we have to show that the glued slices act as those of a $4\times4\times4$ cube. In every frame we replace each side of depth $3$ by the opposite side. The slices $s_{2,a}$ and $s_{3,\bar a}^{-1}$ then both rotate, in the same way, the frames in which a side of depth $2$ or $3$ equals $a$. If only one side changes, the triple becomes left-handed, and we also exchange two sides of the same class:
\[
  (f,g,h)\mapsto(g,f,\bar h),\qquad(f,g,h)\mapsto(f,\bar h,g),\qquad(f,g,h)\mapsto(f,h,\bar g)
\]
for the wings of depth $3$ and the centres $(2,3)$ and $(3,2)$. On the centres $(3,3)$ two sides change and the orientation is preserved; on the other pieces nothing changes. For $L^{(i)}$ both factors of $A$ are representations of the same group $S_{24}$, which acts on the glued centres. So $A$ contains exactly one line on which $S_{24}$ acts by a one-dimensional representation (two lines if $\nu=\nu'$; Remark~\ref{rem:self} at the end of this section shows that the second one does no harm). Let it be spanned by the unit vector $Y_i$.

\begin{proposition}[computer]\label{prop:A}
Let $V^\circ=\kappa^\circ\otimes\lambda^\circ\otimes\mu^\circ$ with irreducible factors be a representation for the $4\times4\times4$ cube with $\dim\kappa^\circ=1$ and $\dim\mu^\circ>1$, where $\mu^\circ$ occurs in $\nu\otimes\tilde\nu$. Then $L\ge\ell$ on $V^\circ$, where $\ell=0.75$ if $\nu$ has at most two boxes outside the first row or outside the first column, and $\ell=0.72$ otherwise.
\end{proposition}
This is proved like Theorem~\ref{thm:four}, with the same certified bounds; the changes are described in Appendix~\ref{app:A}. We apply it to all summands of $(A\ominus Y_i)\otimes B$. On $Y_i\otimes B$ the inner slices of the glued cube act on the wings only, by commuting elements of order four, because they are even permutations of the centres. So $L^{(i)}\ge1$ there unless all six characters vanish. Therefore
\begin{equation}\label{eq:Qi}
  L^{(i)}\ge\ell(1-Q_i),\qquad Q_i=|Y_i\rangle\langle Y_i|\otimes P_i,
\end{equation}
where $P_i$ is the projection of $B$ onto the vectors that are fixed by the six glued slices of depths $2,3$. Averaging the two identities,
\begin{equation}\label{eq:avg}
  L\ge\ell+\bar D-\tfrac\ell2(Q_1+Q_2),\qquad\bar D=\tfrac12(D_1+D_2)\ge0 .
\end{equation}

On $B$ the operator $\bar D$ acts only through the characters $(\chi_2,\chi_3)\in\Z_4^6\times\Z_4^6$ of the slices of depths $2$ and $3$. We call the joint eigenspaces of these twelve slices on $B$ \emph{sectors}, and write $\chi_2(a)$, $\chi_3(a)$ for the entries at the side $a$. The projection $Q_1$ is nonzero only for $\chi_3=-\chi_2$, and $Q_2$ only for $\chi_3(\bar a)=\chi_2(a)$ for all $a$. If $\tilde\nu=\nu'$, we write $\tilde\nu$ as $\nu$ times a sign; the sign is $-1$ for every single slice of depth $2$ or $3$, so it is absorbed by adding $\two$ to $\chi_2$ and to $\chi_3$, and this preserves both conditions. So $\tilde\nu=\nu$ from now on. In each sector $(\chi_2,\chi_3)$ we get a condition on $A$ alone: $L\ge x$ if
\begin{equation}\label{eq:K}
  \tfrac\ell2\,\bigl\|\bigl(\langle Y_i|(\bar D+\ell-x)^{-1}|Y_j\rangle\bigr)_{i,j}\bigr\|\le1,
\end{equation}
where $i,j$ run over the vectors present in the sector. Both are present if $\chi_3=-\chi_2$ and $\chi_2(\bar a)=-\chi_2(a)$. In such a sector the right multiplication of the frames by $\operatorname{diag}(-1,1,-1)$ on $(2,3)$ and by $\operatorname{diag}(-1,-1,1)$ on $(3,2)$ commutes with $\bar D$ and exchanges $Y_1$ and $Y_2$; so the matrix has the eigenvectors $(1,\pm1)$.

\begin{proposition}[computer, exact arithmetic]\label{prop:B}
For $x=0.697225>\ms$, for all $1573$ shapes $\nu$ with $\dim\nu>1$ and all sectors, the left-hand side of \eqref{eq:K} is less than $1$.
\end{proposition}
\begin{proof}
Since $\nu$ has a real model, $A$ is the space of operators on $\nu$, and $\bar D$ acts on it by a combination of left and right multiplications by permutations. $Y_1$ is the normalized identity, and $Y_2$ is the normalized operator of the permutation that the second gluing adds, of cycle type $(2^{12})$. So the moments $m_k=\langle u|\bar D^k|u\rangle$, $k\le4$, for $u=Y_1$, $Y_2$ and $u=(Y_1\pm Y_2)/\sqrt2$ are rational combinations of the normalized characters $\tr\nu(\pi)/\dim\nu$, $\pi\in S_{24}$. Only $76$ cycle types occur. Up to the symmetries of the cube and complex conjugation there are $292$ tests, that is, pairs of a sector and a vector $u$: $136$ for each of $Y_1$, $Y_2$ and $10$ for each of $Y_1\pm Y_2$. Their coefficients do not depend on $\nu$. Let $e=\ell-x>0$. For all real $t_1,t_2\ne-e$ and $t\ge0$,
\begin{equation}\label{eq:p}
  \frac1{t+e}\le p(t):=\frac1{t+e}\Bigl(1+\frac{t(t-t_1)^2(t-t_2)^2}{e(e+t_1)^2(e+t_2)^2}\Bigr),
\end{equation}
and $p$ is a polynomial of degree $4$, because the bracket vanishes at $t=-e$. In a sector with one vector $Y_i$ the norm in \eqref{eq:K} is $\langle Y_i|(\bar D+\ell-x)^{-1}|Y_i\rangle$. In a sector with two vectors the matrix has equal diagonal entries and a real symmetric form, so its norm is the larger one of the values $\langle u|(\bar D+\ell-x)^{-1}|u\rangle$ for the two vectors $u=(Y_1\pm Y_2)/\sqrt2$. So the left-hand side of \eqref{eq:K} is at most the largest $\frac\ell2\sum_kp_km_k$ for these $u$, where $p_k$ are the coefficients of $p$. For fixed $t_1,t_2$ this is a linear function of the normalized characters.

With $(t_1,t_2)=(4,\frac{31}4)$ it is less than $1$ for all shapes and all sectors, except for the shapes $(23,1)$, $(22,2)$, $(22,1,1)$, $(21,3)$, $(21,2,1)$, $(21,1,1,1)$, $(20,4)$, $(20,3,1)$, $(20,2,2)$ and their transposes, which we treat separately. For these we use $(t_1,t_2)\in\{(\frac72,\frac{33}4),(\frac52,\frac{25}4)\}$ if $\ell=0.72$ and $(t_1,t_2)\in\{(\frac{13}4,9),(\frac32,\frac{13}4)\}$ if $\ell=0.75$; in each sector one of the two polynomials is sufficient. The largest value is $0.9422$, for $(21,3)$.
\end{proof}
Together with \eqref{eq:avg} this proves $L\ge\ms$ on the exceptional family, and with Theorem~\ref{thm:four} and Propositions~\ref{prop:reduce} and~\ref{prop:corners} it proves Theorem~\ref{thm:even}.

\begin{remark}\label{rem:self}
If $\nu=\nu'$ ($11$ shapes), $A$ contains two such lines, a trivial one and a sign. Outer glued slices act on the centres by one $4$-cycle, which is odd, and inner ones by two. So, together with the one-dimensional $\kappa,\mu_{22},\mu_{33}$, all outer slices act on one of the lines by $1$ and on the other one by $-1$, apart from their action on $B$. On the second line we have representations of the type $(\sgn,\lambda^\circ,(24))$. If $\dim\lambda^\circ>1$, then $L^{(i)}\ge0.72$ by the part of Appendix~\ref{app:A} on one orbit; if $\dim\lambda^\circ=1$, the outer slices act by $-1$ and $L^{(i)}\ge6$. The shapes with $\nu=\nu'$ have more than two boxes outside the first row and column, so $\ell=0.72$ for them, and only the first line enters $Q_i$.
\end{remark}

\section{The \texorpdfstring{$2\times2\times2$}{2x2x2} cube}\label{sec:two}
We prove Theorem~\ref{thm:two}. Let $P_h$ be the transition operator, and for an irreducible representation $\kappa$ of $\Z_3\wr S_8$ let $\gap_\kappa(h)=1-\lambda_{\max}(P_h|_\kappa)$. Since $P_h$ depends on $h$ affinely, $\lambda_{\max}$ is convex, and $\gap_\kappa$ is a concave function of $h$. On $G_2$ the representation $\kappa$ does not change, up to equivalence and complex conjugation, if its three partitions are permuted. This leaves $162$ classes.

\emph{Two critical classes.} On $(2^4|-|-)$, of dimension $14$, and $(6|1|1)$, of dimension $56$, the characteristic polynomial of $12P_h$ factors over $\mathbb Q(h)$. For $(2^4|-|-)$ one factor is the cubic polynomial in the theorem; for $(6|1|1)$ one factor is $x^2-(8h+12)x-16h^2+96h+16$, whose larger root is $12(1-\gamma_B(h))$. The cubic polynomial takes the value $320(h-1)^3<0$ at $x=8+4h$, so $\gamma_A(h)\le\frac{1-h}3$. All other factors have no root larger than $8+4h$. The complete factorizations, with multiplicities, are identities in $\mathbb Z[x,h]$. Both sides have coefficients of bounded degree in $h$, and the program compares them exactly at sufficiently many values of $h$.

\emph{The other classes.} For the $159$ classes other than these two and the trivial one, Cholesky factorizations show, with a margin of $10^{-4}$, that
\begin{equation}\label{eq:nodes}
  \gap_\kappa(0)>0.145,\qquad\gap_\kappa(0.3)>0.1625,\qquad\gap_\kappa(0.6)>0.136 .
\end{equation}
By concavity, and because $\gap_\kappa(1)\ge0$, $\gap_\kappa$ is at least the piecewise linear function through these values and $0$ at $h=1$. Exact polynomial inequalities show that this function is larger than $\gamma_B$ on $[0,0.3]$ and larger than $\gamma_A$ on $[0.3,0.6]$. On $[0.6,1)$ it equals $0.34(1-h)>\frac{1-h}3\ge\gamma_A(h)$. This proves the formula. The two functions cross at the root $h^*\in(0.3062774,0.3062775)$ of $49h^3-13h^2-30h+9$, with the value $0.157819\ldots$ The function $\gamma_B$ increases on $[0,\frac12]$, since $(6-8h)^2>4(8h^2-12h+5)$ for $h<\frac12$. The function $\gamma_A=\gap_{(2^4|-|-)}$ is concave, and $\gamma_A(0.1)>0.165>\gamma_A(h^*)$, so it decreases after $h^*$. Hence the minimum is largest at $h^*$.\qed

As a check, a second program without representations worked with functions on all $88{,}179{,}840$ elements of $G_2$ for $h=0$, $0.2$ and $\frac13$ and found the same values numerically.

\section{A lower bound for odd \texorpdfstring{$n$}{n}}\label{sec:all}
This section has two parts. Cases~1--3 reduce odd $n$ to the $5\times5\times5$ cube and to representations with $\dim\eta>1$; this reduction is also the starting point of \cite{Pod27d}, where the exact value is proved. The cases (3a)--(3e) then prove the bound of Theorem~\ref{thm:all}, with no large computation beyond (T1).

Let $n=2M+1$. The slices have the depths $1,\dots,M$; the three middle slices, which we give the depth $0$, do not move. In addition to the orbits of Section~\ref{sec:setup} there are
\begin{itemize}
\item the $12$ middle edges, on which the outer slices act as the faces of the $3\times3\times3$ cube and the other slices trivially; here we have an irreducible representation $\varepsilon$ of $H$;
\item for each $i\ge2$ the $24$ centres $(i,0)$, with a representation $\eta_i$ of $S_{24}$. In the frame of such a centre one side has depth $0$. The outer slices act on them by six disjoint $4$-cycles, those of depth $i$ also by six disjoint $4$-cycles, and all others trivially.
\end{itemize}
The gluing of Section~\ref{sec:glue} works as before; the class of depth $0$ is $0$. If $\cl(i)=1$, the slices of the glued cube act on the centres $(i,0)$ as on the edge stickers of the middle edges.

For $n=3$ we have $m(3)=\frac12$ by Theorem~\ref{thm:three}. Let $n\ge5$ and let
\[
  V=\kappa\otimes\varepsilon\otimes\bigotimes_j\lambda_j\otimes\bigotimes_{i,j}\mu_{ij}\otimes\bigotimes_i\eta_i .
\]

\emph{Case 1: $\varepsilon$ and all $\eta_i$ are one-dimensional.} A sign of $\eta_i$ is $-1$ on the slices of depths $1$ and $i$, a sign of $\lambda_i$ on those of depth $i$, a sign of $\kappa$ or $\varepsilon$ on those of depth $1$. So we can absorb the signs of $\varepsilon$ and $\eta_i$ in $\kappa$ and $\lambda_i$, and $V$ is a representation that occurs for the cube with $2M$ layers. Theorem~\ref{thm:even} gives $L\ge\ms$ on the complement of the invariant vectors.

\emph{Case 2: all $\eta_i$ are one-dimensional and $\dim\varepsilon>1$.} Glue all depths to depth $1$. We obtain a representation of $G_3$, on whose edges we have $\varepsilon$ up to a sign. $G_3$ contains $1\times H_0'$, and an irreducible representation of $H$ with an $H_0'$-invariant vector is one-dimensional, since $H/H_0'$ is abelian. So there are no invariant vectors, and $L\ge\frac12$ by Theorem~\ref{thm:three}.

\emph{Case 3: $\dim\eta_i>1$ for some $i$.} We put $\cl(i)=2$ and $\cl=1$ elsewhere, and obtain a representation of $G_5$. It carries $\eta=\eta_i$ on the centres $(2,0)$. We decompose the other parts, so that now
\[
  V=\kappa\otimes\varepsilon\otimes\lambda\otimes\mu\otimes\eta,\qquad\dim\eta>1,
\]
with irreducible factors on the corners, the middle edges, the wings, the centres $(2,2)$ and the centres $(2,0)$. Let $P^{\mu\eta}_\psi$ be the joint projections for the outer slices on $\mu\otimes\eta$, and $P^{\lambda\eta}_\chi$ those for the inner slices on $\lambda\otimes\eta$. Then, as in \eqref{eq:in} and \eqref{eq:out},
\[
  \Lout=\sum_\psi L^\psi(\kappa\otimes(\lambda\otimes\varepsilon)|_H)\otimes P_\psi^{\mu\eta},\qquad\Lin=\sum_\chi L^\chi(\mu|_H)\otimes P_\chi^{\lambda\eta}.
\]
We use the following fact about two projections $\Pi,\Pi'$: if $\|\Pi\Pi'\|^2\le\theta$ and $A\ge\alpha(1-\Pi)$, $A'\ge\beta(1-\Pi')$, then
\[
  A+A'\ge\phi(\alpha,\beta,\theta)=\tfrac12\bigl(\alpha+\beta-\sqrt{(\alpha+\beta)^2-4\alpha\beta(1-\theta)}\bigr).
\]
It is enough to check this for the span of two vectors. We write $\alpha=0.4999$.

\emph{(3a) $\dim\kappa>1$.} $L\ge\Lout\ge\frac3{14}$ by Lemma~\ref{lem:seven}.

From now on $\dim\kappa=1$. Then $\Lout\ge\alpha(1-\Pi_{\mathrm{out}})$ and $\Lin\ge\alpha(1-\Pi_{\mathrm{in}})$ by (T1), where $\Pi_{\mathrm{out}}$ and $\Pi_{\mathrm{in}}$ are the projections onto the kernels. The kernels are spanned by one-dimensional constituents of $H_0$: with the projections $T_0$, $T_\two$ of $\lambda\otimes\varepsilon$ onto the vectors on which $H_0$ acts trivially and by the sign, and $T^\mu_0$, $T^\mu_\two$ for $\mu$,
\[
  \Pi_{\mathrm{out}}\le(T_0+T_\two)\otimes1,\qquad\Pi_{\mathrm{in}}\le(T^\mu_0+T^\mu_\two)\otimes1 .
\]

\emph{(3b) $\dim\mu>1$.} Let $u$ be a unit vector in the range of $\Pi_{\mathrm{out}}$. This range is an orthogonal sum over the types $\zero,\two$ and over the joint eigenspaces of the outer slices on $\eta$; in each summand the outer slices act on $\mu$ by a fixed character $\xi$. The projection $T_0^\mu+T_\two^\mu$ respects this decomposition. So $\|\Pi_{\mathrm{in}}u\|^2\le\max_\xi\|(T_0^\mu+T_\two^\mu)P_\xi^\mu\|^2\le\max_\xi p_\xi(\mu)$. By Lemma~\ref{lem:lines} only one of the two types occurs in $\mu$. The largest value of $p_\xi(\mu)$ over all shapes is $\frac{19}{88}$, for $(22,2)$. Hence $L\ge\phi(\alpha,\alpha,\frac{19}{88})>0.267$.

\emph{(3c) $\dim\mu=1$, and $\varepsilon$ is one-dimensional, $\dim\lambda>1$.} The inner slices are even permutations of the centres $(2,2)$. So $\Lin=\sum_\chi N(\chi)P_\chi^{\lambda\eta}\ge1-\Pi_{\mathrm{in}}$. The argument of (3b) with the roles of $\lambda$ and $\mu$ exchanged gives $L\ge\phi(\alpha,1,\frac{19}{88})>0.337$.

\emph{(3d) $\dim\mu=1$, $\dim\varepsilon>1$.} If $\dim\lambda=1$, then $\lambda\otimes\varepsilon$ has no one-dimensional constituent, and $L\ge\Lout\ge\alpha$. Let $\dim\lambda>1$. Again $\Lin\ge1-\Pi_{\mathrm{in}}$ with $\Pi_{\mathrm{in}}=P_0^{\lambda\eta}$. The range of $\Pi_{\mathrm{in}}$ is the orthogonal sum over the joint eigenspaces of the inner slices on $\eta$, and in each summand they act on $\lambda$ by a fixed character $\xi$. So
\[
  \|\Pi_{\mathrm{out}}\Pi_{\mathrm{in}}\|^2\le\max_\xi\bigl\|(T_0+T_\two)(P_\xi^\lambda\otimes1_\varepsilon)\bigr\|^2 .
\]
Consider the elements $z_a\in H_0$ from the proof of Lemma~\ref{lem:lines}, one for each axis. $P^\lambda_\xi\otimes1$ commutes with $z_a\otimes z_a$, and on its range $z_a\otimes1$ is a scalar $\zeta_a$. So $1\otimes z_a$ acts on $(P^\lambda_\xi\otimes1)T_0$ by $\zeta_a^{-1}$ and on $(P^\lambda_\xi\otimes1)T_\two$ by $-\zeta_a^{-1}$. Hence these two operators have orthogonal ranges, and the maximum above is the larger one of $\|T_\sigma(P^\lambda_\xi\otimes1)T_\sigma\|$, $\sigma\in\{\zero,\two\}$. Let $P^\lambda_{(\zeta)}\ge P^\lambda_\xi$ be the projection onto the vectors of $\lambda$ with $z_a=\zeta_a$ for the three axes. For $g\in H_0$ we have $(g\otimes g)T_\sigma=\pm T_\sigma$, so $T_\sigma(g\otimes1)T_\sigma=\pm T_\sigma(1\otimes g^{-1})T_\sigma$, and therefore
\[
  T_\sigma(P^\lambda_{(\zeta)}\otimes1)T_\sigma=T_\sigma(1\otimes P^\varepsilon_{(\zeta')})T_\sigma=T_\sigma\Bigl(1\otimes\frac1{|H_0|}\sum_{g\in H_0}gP^\varepsilon_{(\zeta')}g^{-1}\Bigr)T_\sigma
\]
with $\zeta'_a=\pm\zeta_a^{-1}$. If $\varepsilon=(\alpha_1|\beta_1)$ with $\alpha_1\ne\beta_1$, then $\varepsilon|_{H_0}$ is irreducible and the average is the scalar $\operatorname{rank}P^\varepsilon_{(\zeta')}/\dim\varepsilon$. If $\alpha_1=\beta_1$, the average over $H$ is this scalar, and the average over the subgroup $H_0$ of index two is at most twice as large. The three $z_a$ act on the twelve edges by three disjoint $4$-cycles, and their flips disappear if the reference stickers are chosen along the cycles. So the rank can be computed from characters of symmetric groups. For all $\varepsilon$ with $\dim\varepsilon>1$ and all $\zeta'$ the rank is at most $\frac14\dim\varepsilon$, with equality for $(11|1)$, and at most $\frac18\dim\varepsilon$ if $\alpha_1=\beta_1$ (computer, exact arithmetic). Hence $\|\Pi_{\mathrm{out}}\Pi_{\mathrm{in}}\|^2\le\frac14$ and $L\ge\phi(\alpha,1,\frac14)>0.316$.

\emph{(3e) Only $\eta$ is not one-dimensional.} Then every slice acts on $\eta$ by its $4$-cycle times a sign, and the following lemma gives $L\ge0.1972$.

\begin{lemma}\label{lem:orbit}
Let $\tau$ be an irreducible representation of $S_{24}$ with $\dim\tau>1$ on the centres $(2,0)$ of the $5\times5\times5$ cube. Let each of the $12$ slices of depths $1$ and $2$ act by its $4$-cycle times a fourth root of unity. Then the sum of $1-E_s$ over these slices is at least $0.1972$.
\end{lemma}
\begin{proof}
A centre $(2,0)$ is given by its face $f$ and the side $g\ne f,\bar f$ from which it has depth $2$. The $4$-cycle of the outer slice at $p$ moves the centres with $f=p$, that of the inner slice those with $g=p$. Let $i^{\psi_p}$ and $i^{\chi_p}$ be the scalars for the two slices at $p$. By Lemma~\ref{lem:glue} the sum is at least $L^{\psi+\chi}(\tau|_H)$, because the products of two parallel slices act on the $24$ centres as the faces act on the edge stickers of the $3\times3\times3$ cube.

\emph{(a) $\psi+\chi\notin\{\zero,\two\}$.} Then (T1) gives $0.4999$; on one-dimensional constituents the value is at least $1$.

\emph{(b) $\psi+\chi\in\{\zero,\two\}$, but $\psi=\chi=\zero$ and $\psi=\chi=\two$ are excluded.} An outer slice at $p$ and an inner slice at $q\ne p,\bar p$ have $4$-cycles with exactly one common letter. So they act on seven letters. For all irreducible representations of $S_7$ we computed the smallest eigenvalue of the sum of the two terms $1-E$: unless $\psi_p=\chi_q\in\{0,2\}$, it is at least $0.09861$; the value is $1-\frac{\sqrt{13}}4=0.098612\ldots$ If $\psi_p=\chi_q\in\{0,2\}$, it may be $0$, on a one-dimensional representation. (These matrices have order at most $35$. The rounding errors are far below the difference $2\cdot10^{-6}$ between $0.09861$ and the exact value, and a referee program confirmed the bound with integers.) Each slice belongs to four of the $24$ pairs $(p,q)$, so the sum over the slices is $\frac14$ of the sum over the pairs. We show that at least $8$ pairs are good. The pairs $\{p,q\}$ of sides with different axes form the graph of the octahedron, with $12$ edges. If $\chi=-\psi$, a pair is bad only if $\psi_p=\psi_q\in\{0,2\}$. If $\psi$ is not constant, at least $4$ edges join different values, since the graph is $4$-edge-connected; if $\psi$ is constant, it is $\pm1$ and no pair is bad. If $\chi=\two-\psi$, a pair is bad only if $\{\psi_p,\psi_q\}=\{0,2\}$; these edges are contained in a cut, and a cut of this graph has at most $8$ edges. In both cases at least $4$ edges, that is, $8$ pairs, are good, and the sum is at least $\frac14\cdot8\cdot0.09861>0.1972$.

\emph{(c) $\psi=\chi=\zero$;} the case $\psi=\chi=\two$ follows by tensoring with the sign. Glue in two ways, as in Section~\ref{sec:mirror}. Both glued cubes act through the edge group of the $3\times3\times3$ cube, so by Theorem~\ref{thm:three} the sum is at least $\frac12(1-\Pi)$ and at least $\frac12(1-\Pi')$, where $\Pi$ and $\Pi'=\vartheta\Pi\vartheta^{-1}$ project onto the invariants of two conjugates of $H_0$, and $\vartheta:(f,g)\mapsto(f,\bar g)$. The average of the two bounds is $\frac12-\frac14\|\Pi+\Pi'\|\ge\frac14(1-\|\Pi\Pi'\|)$. If $\Pi$ has rank one, $\|\Pi\Pi'\|$ is a value of a zonal spherical function, and the exact table gives at most $\frac{13}{132}$. For the $11$ shapes with rank two it is the norm of a $2\times2$ matrix of such values, and at most $0.096$. So the sum is at least $0.225$.
\end{proof}

The smallest bound is $0.1972$, in case (3e); the true value is $\frac12$ \cite{Pod27d}. For odd $n$ we have $N=3(n-1)$, so $\gap_n\ge\frac{4\cdot0.1972}{9(n-1)}>\frac{0.087}n$; for even $n$ Theorem~\ref{thm:even} gives more.\qed

\section{The conjecture for odd \texorpdfstring{$n$}{n}}\label{sec:odd}
\emph{Note added in version 1.1.} The exact value for odd $n$ has since been proved: $m(n)=\frac12$, that is, $\gap_n=\frac2{9(n-1)}$ \cite{Pod27d}. The proof starts from Cases~1--3 of Section~\ref{sec:all}. This section describes what was known when the first version of this paper appeared.

Let $n\ge5$ be odd. The conjectured value is $m(n)=\frac12$, reached by a function of one middle edge. By cases 1 and 2 of Section~\ref{sec:all} it holds on all representations in which all $\eta_i$ are one-dimensional, and by the gluing in case 3 it is enough to prove it for $n=5$. We describe without proofs what we know about $n=5$; nothing in the rest of this section is used elsewhere.

What remains are representations with $\dim\eta>1$ of two kinds.
\begin{itemize}
\item \emph{Nontrivial corners.} Here it would be enough that $L^\psi(\kappa\otimes\rho)\ge\frac12$ for the $3\times3\times3$ cube, for all $\kappa$ with $\dim\kappa>1$, all $\rho$ and all $\psi\in\Z_4^6$. For $\psi=\zero$, and by \eqref{eq:shift} for $\psi=\two$, this follows from Theorem~\ref{thm:three}. For the other $\psi$ the first version of this paper reported that our program for three faces at a corner and $28$ direct matrices confirm it. The count behind this statement contained a mistake: it spread the weight of a representation evenly over the eight corners. The statement itself is true; a correct count and a proof, with $111$ direct matrices, are in \cite[Section~8]{Pod27d}. The smallest value that we found numerically is $0.926$.
\item \emph{Trivial corners}, where the representations on the wings and on the centres $(2,2)$ are one-dimensional or contain lines as in Lemma~\ref{lem:lines}. Here the edge representation $(11|1)$ or $(1^{11}|1)$ with the eigenvalue $\frac12$ occurs, so there is no room in the estimates, and the method of this paper does not apply. In \cite{Pod27d} it is shown that the vectors with this eigenvalue and the vectors that need the room lie in different joint eigenspaces of three commuting rotations of the wings.
\end{itemize}
Numerical experiments with $32$ families of small representations, of dimension up to $1.5$ million, found no eigenvalue between $0$ and $\frac12$.

\section*{Code}
The programs, the certificate tables, the programs of the second checkers and of the referees described below, and the Lean files are available under the Apache License 2.0, and this text under CC~BY~4.0, at \url{https://github.com/dpodd/rubiks-cube-even-n-spectral-gap}, archived as \href{https://doi.org/10.5281/zenodo.25938913}{doi:10.5281/zenodo.25938913}. One script repeats all final checks from the stored tables, including the check that the cases are exhaustive, with the margin of Appendix~\ref{app:round}. The long computations that produce the tables are started separately; a file lists the command for each table.

\section*{Use of AI tools and acknowledgements}
This work was done with substantial help from AI models, and the author takes responsibility for its content. The proofs, the programs, the Lean files and the text were produced by Claude (Anthropic) working with the author. The idea of gluing slices and the reduction of even $n$ to $n\le6$ are due to Claude Fable; the comparison of two gluings and the proof for $n=4$ were found by Claude Opus. Our program for large three-face matrices is a modification of the one in \cite{Pod27}. Independent programs for the computations of Table~\ref{tab:comp} were written by Gemini Neon (Google) and, for the large three-face matrices, by Astra (OpenAI). Both models also refereed an earlier version of this paper, and their corrections are included; the proof of Theorem~\ref{thm:all} without the case analysis of \cite{Pod27b} follows a suggestion of Astra. The proofs have not been checked by a human specialist.

Version 1.1 changes the presentation: the introduction was rewritten, the figures and Table~\ref{tab:cases} were added, and some notation was changed, following a readability review by Claude Fable. The theorems and their proofs are the same, and no numbered statement has a new number. New are the check of the closest case in exact arithmetic (Appendix~\ref{app:round}), the correction in Section~\ref{sec:odd}, and the references to \cite{Pod27d}.

\appendix
\section{Certificates}\label{app:cert}
Table~\ref{tab:comp} lists the finite computations. ``Cholesky'' means that a factorization of a shifted matrix in double precision succeeds; the shift and the proved error are discussed in Appendix~\ref{app:round}. By the order of a matrix we mean the order after the symmetries have been used.

\begin{table}[p]
\centering\footnotesize\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.0}
\begin{tabular}{>{\raggedright\arraybackslash}p{2.35cm}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{2.75cm}>{\raggedright\arraybackslash}p{2.35cm}>{\raggedright\arraybackslash}p{1.6cm}>{\raggedright\arraybackslash}p{2.55cm}}
\toprule
Statement & Computation & Size & Arithmetic & Proof rests on & Second computation\\
\midrule
Theorem~\ref{thm:two}, \eqref{eq:nodes} & direct matrices & $159$ classes, three values of $h$ & floating point & Neon & ours; also numerically by functions on the whole group\\\addlinespace[1.5pt]
Theorem~\ref{thm:two}, two classes & characteristic polynomials & orders $14$ and $56$ & exact & ours & Neon\\\addlinespace[1.5pt]
Proposition~\ref{prop:edge} & three faces at a corner, belts, direct matrices & $73{,}836$ classes of pairs $(\rho,\chi)$, dimension $\le47{,}520$ & floating point & Neon & ours\\\addlinespace[1.5pt]
Lemma~\ref{lem:lines} & lists of shapes, spherical functions & $77$ zonal and $11$ mixed functions & exact & ours & Neon, Astra\\\addlinespace[1.5pt]
Proposition~\ref{prop:moment} & polynomials & $75$ shapes, $11$ planes, $\Omega^-$ & exact & ours & Astra\\\addlinespace[1.5pt]
Section~\ref{sec:case2}, $M_\zero$ for $(22,2)$ & one matrix & order $252$ & exact & ours & Astra\\\addlinespace[1.5pt]
Sections~\ref{sec:case2}, \ref{sec:case3}, $(22,2)$, the rest & matrices of order $252$; polynomials & $126$ classes of $\chi$, $141$ shapes & floating point & ours & Astra, Neon (not all shapes)\\\addlinespace[1.5pt]
Proposition~\ref{prop:both} & $2\times2$ matrices & $22{,}500$ pairs & exact & Astra & ours, in floating point\\\addlinespace[1.5pt]
Proposition~\ref{prop:corner}, large types & three faces at a corner: pair classes and polynomials & $4\times6{,}546$ types, dimension $\le1{,}505{,}280$ & floating point & Astra & ours\\\addlinespace[1.5pt]
Proposition~\ref{prop:corner}, the rest & direct matrices; count over all $(\kappa,\rho)$ & $76$ matrices & floating point & Neon & ours; the count also by Astra\\\addlinespace[1.5pt]
Proposition~\ref{prop:corners} & three faces at a corner, direct matrices; two polynomials & $35{,}200$ pairs, order $\le560$; $60$ direct matrices & floating point; the two polynomials exact & Neon & ours\\\addlinespace[1.5pt]
Proposition~\ref{prop:A} & as for $n=4$ & $1{,}573$ shapes & as for $n=4$ & ours & Astra, Neon\\\addlinespace[1.5pt]
\eqref{eq:lam18} & three matrices & orders $1016$, $11{,}220$, $10{,}120$ & floating point & ours & Astra, Neon; the last two only numerically, with the values $3.666$ and $3.838$ of $\Lambda$\\\addlinespace[1.5pt]
Proposition~\ref{prop:B} & moments and polynomials & $1{,}573$ shapes, $292$ tests & exact & ours & Neon, Astra, Lean\\\addlinespace[1.5pt]
Section~\ref{sec:all} & characters and spherical functions; $S_7$ & $77$ shapes, $586$ edge representations & exact; $S_7$ in floating point & ours & Astra\\\addlinespace[1.5pt]
Appendix~\ref{app:iv} & norms on $14$ and $16$ points; direct matrices for $(20,4)$ and $(20,2,2)$ & dimension $\le69{,}498$; $8602$ and $17{,}480$ & floating point & Neon & ours\\
\bottomrule
\end{tabular}
\medskip
\caption{The finite computations. ``Floating point'' always means with a proved bound for the rounding error. Neon and Astra are AI models that wrote their own programs, as second checkers from a statement of the claims or as referees; ``ours'' are the programs written with Claude.}\label{tab:comp}
\end{table}

\subsection{The edge group}
For $\rho=(\alpha|\beta)$ and $\chi\in\Z_4^6$ three kinds of certificates are used. (1) Each face meets four corners of the cube, so $L^\chi=\frac14\sum_vL_v$, where $L_v$ is the sum over the three faces at the corner $v$. These move $9$ edges, so $L_v$ is bounded by its values on the representations of $\Z_2\wr S_9$. (2) Each face belongs to two of the three \emph{belts}, a belt being the four faces around an axis, so $L^\chi=\frac12\sum_{\text{belts}}$. The flips in the four faces of a belt disappear after a change of the reference stickers of the edges. So a belt is bounded on representations of $S_{12}$, namely on the constituents of the representation induced from $S^\alpha\otimes S^\beta$. (3) The remaining pairs are treated by a factorization of the matrix itself. For every pair $(\rho,\chi)$, up to the symmetries \eqref{eq:shift}, rotations and reflections of the cube and complex conjugation, a program checks that one of the three kinds of certificate is present.

\subsection{Three faces with corners}
Let $P_1,P_2,P_3$ be the projections for the three faces at a corner, one of them possibly for a character $k\ne0$, and $g(C,E)=3-\lambda_{\max}(P_1+P_2+P_3)$ on $C\otimes E$. Then
\begin{equation}\label{eq:weights}
  L^\zero(\kappa\otimes\rho)\ge2\sum_C\frac{\dim C}{\dim\kappa}\min_Eg(C,E),
\end{equation}
where $C$ runs over the constituents of $\kappa$ restricted to $\Z_3\wr S_7$ and $E$ over those of $\rho$ restricted to $\Z_2\wr S_9$: the minimum over $E$ is taken for each $C$ separately. For a corner let $\Pi_C$ be the projection of $\kappa$ onto the type $C$ for the group $\Z_3\wr S_7$ of the other seven corners. The group $\Z_3\wr S_8$ permutes these eight projections, so by Schur's lemma their average is the scalar $\dim C/\dim\kappa$; the restriction is multiplicity-free.

The certified bounds are: $g\ge0.175$ for all types and one character $k\in\{1,2,3\}$, which gives the first part of Proposition~\ref{prop:corner}; and, without characters, $g\ge0.349$ for $4{,}616$ types, $g\ge0.28$ for $1{,}914$ other ones, all of dimension larger than $60{,}000$, and separate values for $16$ small types. With \eqref{eq:weights} this gives the second part, except for $\kappa=(7|1|-)$, $(7,1|-|-)$ and their transposes. For these the weights of the one-dimensional types $C$ are large, and for $126$ of the $94{,}080$ pairs $(\kappa,\rho)$ we need the matrix $L^\zero(\kappa\otimes\rho)$ itself; up to symmetry these are $63$ of the $76$ matrices that we factorized.

Types of large dimension are treated by the method of \cite{Pod27}, described in \cite[Appendix B.1]{Pod27b}. Suppose that $S=P_1+P_2+P_3$ has an eigenvector $v$ with eigenvalue $\lambda\ge3-g_0$; in this subsection $\lambda$ is an eigenvalue and not a shape. Then $P_1v$ is long and $P_2$ almost preserves it: $\|P_2P_1v\|^2\ge\kappa_0\|P_1v\|^2$. Without characters the rotation of order three gives $\|P_1v\|^2=\lambda/3$ and $\kappa_0=\frac14(\lambda-1)^2$. With one character, on $P_1$, there is less symmetry.

\begin{lemma}\label{lem:theta}
Let the character $k$ belong to $P_1$ only. Every eigenspace of $S$ contains a unit vector $v$ with $\|P_2v\|=\|P_3v\|$ and $\langle P_1v,P_3v\rangle=\overline{\langle P_1v,P_2v\rangle}$. For $\lambda>2$ it satisfies
\[
  \|P_1v\|^2\ge\frac{\lambda(\lambda-2)}{2\lambda-3},\qquad\|P_2P_1v\|^2\ge\tfrac12(\lambda-1)(\lambda-2)\|P_1v\|^2 .
\]
\end{lemma}
\begin{proof}
Let $m$ be the reflection of the cube that fixes the corner and the face of $P_1$ and exchanges the other two faces. It inverts quarter turns. On corners and edges it acts by an element $w$ of $(\Z_3\wr S_7)\times(\Z_2\wr S_9)$ followed by the automorphism that inverts the twists. In Young's orthogonal form \cite{JamesKerber81} complex conjugation induces this automorphism. So there is an antiunitary $\Theta$ on $C\otimes E$ with $\Theta\rho(g)\Theta^{-1}=\rho(mgm^{-1})$. It commutes with $P_1$, since $m$ inverts the turn and $\Theta$ conjugates $i$, and exchanges $P_2$ and $P_3$. Since $m^2=1$, $\Theta^2$ is the action of a central element. Its corner part $(z,\dots,z)$ has total twist $7z=0$, so $z=0$. Its edge part is the square of an element of $\Z_2\wr S_9$, so it has total flip $0$, while the nontrivial central element has total flip $9$. Hence $\Theta^2=1$, and every eigenspace contains a unit vector with $\Theta v=v$. This gives the two symmetric properties.

Put $b=\operatorname{Re}\langle P_2v,P_3v\rangle/\|P_2v\|^2\le1$ and $a=\operatorname{Re}\langle P_1v,P_2v\rangle/(\|P_1v\|\|P_2v\|)$. Taking inner products of $Sv=\lambda v$ with $P_1v$ and $P_2v$, we get $(\lambda-1)\|P_1v\|=2a\|P_2v\|$ and $(\lambda-1-b)\|P_2v\|=a\|P_1v\|$. So $a^2=\frac12(\lambda-1)(\lambda-1-b)\ge\frac12(\lambda-1)(\lambda-2)$, and $\|P_2P_1v\|\ge|\langle P_2P_1v,P_2v\rangle|/\|P_2v\|\ge a\|P_1v\|$. Finally $\|P_1v\|^2+2\|P_2v\|^2=\lambda$ and $\|P_2v\|^2/\|P_1v\|^2=\frac{\lambda-1}{2(\lambda-1-b)}\le\frac{\lambda-1}{2(\lambda-2)}$.
\end{proof}

The operators $P_1$ and $P_2$ live on a smaller group, $(\Z_3\wr S_6)\times(\Z_2\wr S_7)$. For each of its irreducible representations Cholesky factorizations prove
\begin{equation}\label{eq:probe}
  P_1P_2P_1\le a'P_1+ZZ^*
\end{equation}
with a matrix $Z$ that has few columns, the \emph{probe vectors}. So $\|Z^*v\|^2\ge(\kappa_0-a')\|P_1v\|^2$, and $v$ has a definite overlap with the probe vectors. Then a Chebyshev polynomial of $S$ is applied to them. It enlarges the component along $v$ by a known factor, so the norm of the result would be larger than a known bound. The program computes this norm and finds it below the bound. Hence there is no such eigenvector.

The second program (Astra) uses the same principle in a form that needs no lemma about symmetry. With $v$ as above, all three pairs of faces and any $r>0$,
\[
  2\operatorname{Re}\langle P_iv,P_jv\rangle\le r\|P_jv\|^2+r^{-1}\|P_jP_iv\|^2,\qquad P_iP_jP_i\le r^2P_i+Z_{ij}Z_{ij}^* ,
\]
and the sum over the pairs gives $\sum\|Z_{ij}^*v\|^2\ge r\lambda(\lambda-1-2r)$. This is positive for $r<\frac12(\lambda-1)$. For small types the matrix of $S$ itself is factorized.

\section{Rounding errors}\label{app:round}
\emph{The margin.} Put $\delta=3\cdot10^{-5}$. In all criteria of Sections~\ref{sec:four}, \ref{sec:mirror} and \ref{sec:all} we replace every certified lower bound $g$ by $g-\delta$ and every certified norm $r$ by $r+\delta$. This includes the bounds $0.349$, $0.28$, $0.35$, $0.55$, $0.59$ and $\frac3{14}$, and the numbers $c$. The exception is the number $0.09861$ for $S_7$ in Lemma~\ref{lem:orbit}, which comes from matrices of order at most $35$. All criteria still hold; the script that checks this is part of the release and asserts that each case is covered. The closest ones are the smallest eigenvalue of $M_\zero$ for $(22,2)$, $0.69784$ with these changes, against $\ms=0.69722\ldots$, and the norm $0.9973$ in Proposition~\ref{prop:both}, against $1$. So it is enough that each certified number is correct up to $\delta$. For Theorem~\ref{thm:two} and Proposition~\ref{prop:corners} the thresholds are met with a margin of $10^{-4}$ and $10^{-6}$, except for the cases with exact polynomials.

\emph{Cholesky factorizations.} Let $u=2^{-53}$ and $\gamma_k=ku/(1-ku)$. If the factorization of a stored real symmetric matrix $A$ of order $r$ succeeds in floating-point arithmetic, then
\[
  \lambda_{\min}(A)\ge-\frac{\gamma_{r+1}}{1-\gamma_{r+1}}\tr A
\]
\cite[Section 10.1]{Higham02}, in whatever order the inner products are summed; for complex matrices the constant is larger by a factor of at most $4$. To this one adds the error of the stored matrix. The second programs for Propositions~\ref{prop:edge} and \ref{prop:corners}, for the direct matrices in Proposition~\ref{prop:corner}, for (T3), \eqref{eq:nodes} and for the norms in Appendix~\ref{app:iv} compute this error for every matrix from its trace, the number of factors in Young's orthogonal form, and the measured defects of the bases in which the matrix is split into blocks, and write it into the table. The largest total error is $1.6\cdot10^{-7}$, except for one matrix of dimension $29{,}700$, where a basis was stored in single precision: there the error bound is $0.033$, and the certified bound, $0.802$, is still above the required $0.785$. The derivations are in the files \texttt{second/edges/report.md} and \texttt{second/rest/report.md} of the repository. Our own programs for the same matrices subtract fixed amounts between $10^{-9}$ and $10^{-6}$; we use them as a second confirmation only.

The three matrices of Appendix~\ref{app:A} have entries $a/\sqrt{bc}$ with integers $4a,b,c$, which are exact up to the relative error $6u$. Their traces are at most $2.8\cdot10^5$, and the total error is below $4\cdot10^{-7}$. 

\emph{The shape $(22,2)$.} The closest case, $M_\zero>\ms$ in Section~\ref{sec:case2}, is decided in exact arithmetic. We work on the functions on the $276$ pairs of letters, add a positive multiple of $J^*J$, where $J$ is the incidence matrix of letters and pairs, whose kernel is $(22,2)$, and lower all numbers $g(\psi)$ by $\delta$. The result, minus $0.6978$, is a rational matrix $A$. An approximate Cholesky factor of $A$ is rounded to a matrix $R$ with entries in $2^{-40}\Z$. The matrix $A-RR^*$ is computed in integers, and its diagonal entries are larger than the sums of the absolute values of the other entries in their rows. So $A>0$ (program \texttt{m0\_exact.py}). A referee program for the same matrix, with integers and written independently, agrees. The other matrices of order $252$ and $276$ were treated with ordinary eigenvalue routines. Their errors are many orders of magnitude smaller than the margins: the norms computed from them are at most $0.8365$ and have to be at most $1$.

A warning: the Cholesky routine in OpenBLAS~0.3.34, which comes with numpy~2.5.5, turned out to fail at random at order $11{,}220$. In the failures that we saw it crashed or rejected a positive definite matrix; we never saw it accept a wrong one, and in tests at orders up to $10{,}000$ it did not fail. Therefore we factorized all matrices of order above $8000$, and the three matrices of Appendix~\ref{app:A}, with a routine of our own, and the second programs, on which the proof rests for the other Cholesky factorizations, do not use such a library.

\emph{Large three-face matrices.} The proof rests on the second program, the one by Astra. It works in single precision with probe vectors, and its report (\texttt{second/three\_faces/report.md}) contains a complete error analysis: inequality \eqref{eq:probe} is verified with an allowance of $2\cdot10^{-6}$, the local error of each step of the recurrence is bounded from the row sums of the actual factors, and the test of the final norm includes these errors with their growth factors. No assumption on the other eigenvalues is used. The thresholds $0.175$, $0.28$ and $0.349$ and the separate values for the $16$ small types were proved for all $4\cdot6546$ types. Our own program gives the same result for all types, with the constants
\begin{center}
\begin{tabular}{llllll}
\toprule
$g_0$ & $\kappa_0$ & $q$ & $a'$ & overlap & accepted\\
\midrule
$0.349$ & $0.68145$ & $0.88366$ & $0.67725$ & $0.0036964$ & $0.0036426$\\
$0.28$ & $0.73960$ & $0.90666$ & $0.73540$ & $0.0037928$ & $0.0037389$\\
$0.175$, character & $0.75281$ & $0.87948$ & $0.74860$ & $0.0036899$ & $0.0036000$\\
\bottomrule
\end{tabular}
\end{center}
Here $\kappa_0$ and $q$ are lower bounds for $\|P_2P_1v\|^2/\|P_1v\|^2$ and $\|P_1v\|^2$ at $\lambda=3-g_0$, ``overlap'' is the resulting lower bound for the squared overlap with the probe vectors after subtracting the allowances, and ``accepted'' is the largest upper bound that the polynomial step accepts.

\emph{Polynomial inequalities.} Propositions~\ref{prop:moment} and \ref{prop:B} are checked with fractions. For the shape $(22,2)$ the inequalities $q_j(s)\ge f(6-s)$ are checked in double precision on $2\cdot10^6$ intervals, where on each interval the left end is used for positive terms and the right end for negative ones and for $f$. The margin is $10^{-9}$; written as polynomials in $s/6\in[0,1]$, the $q_j$ have $16$ coefficients of absolute value less than $1000$, so the evaluation error is below $10^{-10}$. Two referee programs found and verified similar polynomials in exact arithmetic.

\section{Proof of Proposition~\ref*{prop:A}}\label{app:A}
We write $\kappa,\lambda,\mu$ for $\kappa^\circ,\lambda^\circ,\mu^\circ$. Now $\dim\kappa=1$ and the target is $x=0.75$ or $0.72$ instead of $\ms$. The cases are those of Section~\ref{sec:four}. In the first four of the five cases below $\dim\lambda>1$, and we reach $0.75$ for all shapes.

\emph{No lines.} $L\ge2\cdot0.4999$.

\emph{Lines on one side.} We use \eqref{eq:mom} with $\ell=0.4999$ in place of $\frac3{14}$, because $\dim\kappa=1$. All $76$ shapes with even rows pass, the worst being $(22,2)$ with $0.9591$; for $\Omega^-$ the value is $0.2011$.

\emph{Lines on both sides, without $(22,2)$ and its transpose.} Let $\kappa$ be trivial, as in Section~\ref{sec:case3}. Let $Q_1=T_\mu\otimes P^\lambda_{\sigma_\mu}$ and $Q_2=P_{\sigma_\lambda}^\mu\otimes T_\lambda$ be the projections onto the kernels of $\Lin$ and $\Lout$, and $p=\|Q_1Q_2\|^2$. Then $\Lin\ge c(1-Q_1)$ and $\Lout\ge d(1-Q_2)$, where $c,d=0.622$, or $0.4999$ for special shapes and for shapes with $\Omega^-$. Put
\[
  W=(\Lin+cQ_1)+(\Lout+dQ_2)-x\ge c+d-x>0 .
\]
$L\ge x$ is equivalent to $cQ_1+dQ_2\le W$, and for this it is enough that $c\,\|Q_1W^{-1}Q_1\|+d\,\|Q_2W^{-1}Q_2\|\le1$. For the first term we use $W\ge c+\Lout+dQ_2-x$. The right-hand side commutes with $Q_2$; on the range of $Q_2$ it is $c+d-x$, and on the complement it is $c+\Lout-x$. Let $q$ be a polynomial as in Section~\ref{sec:case2} for $f(t)=c/(c+t-x)$ and the bound $\ell$ that holds on this complement. If also $q(6)\ge0$, then $c(1-Q_2)(c+\Lout-x)^{-1}\le q(6-\Lout)$ on all sectors of $\psi$ that we need, those with $P_\psi^\mu T_\mu\ne0$. So
\[
  c\,\|Q_1W^{-1}Q_1\|\le\frac{c\,p}{c+d-x}+M_\mu(c,\ell,x),
\]
where $M_\mu(c,\ell,x)$ is the bound \eqref{eq:mom} (or its version for planes). If $\mu$ contains $\Omega$, these $\psi$ are paired, and $\ell=0.698$ by (T1$'$) and (T2), except that $\ell=0.4999$ if $\lambda$ is special or contains $\Omega^-$. If $\mu$ contains $\Omega^-$, they are antipaired, and $\ell=0.622$ or $0.4999$ by (T1). The second term is treated in the same way. So $L\ge x$ follows from
\begin{equation}\label{eq:sum}
  M_\mu(c,\ell,x)+M_\lambda(d,\ell',x)+\frac{(c+d)\,p}{c+d-x}\le1,\qquad p\le p_{\sigma_\lambda}(\mu)\,p_{\sigma_\mu}(\lambda).
\end{equation}
It holds for all $5{,}776$ pairs formed from the $75$ shapes and $\Omega^-$, with the transposes of one or both of them; the largest value is $0.9808$.

\emph{Lines on both sides, with $(22,2)$.} By the symmetries let $\mu=(22,2)$ and $\kappa\in\{1,\sgn\}$, with $\sigma_\kappa$ as in Section~\ref{sec:case3}. There are four combinations of $\kappa$ and the type of the line in $\lambda$.
\begin{itemize}
\item \emph{$\lambda$ contains $\Omega$ and $\kappa=\sgn$, or $\lambda$ contains $\Omega^-$ and $\kappa=1$.} Then $\sigma_\lambda+\sigma_\kappa=\two$, and $P_\two^{(22,2)}=0$. The kernel of $\Lout$ is $0$, and $\Lout\ge0.4999$. This is the case of lines on one side.
\item \emph{$\lambda$ contains $\Omega^-$ and $\kappa=\sgn$.} Both kernels may be different from $0$, but $p=0$. With separate polynomials for the classes of $\psi$, as in Section~\ref{sec:case2}, and the bounds $0.4999$ for $\psi=\zero$ and $0.785$, $0.7121$ for the others, the first term in \eqref{eq:sum} is $0.7994$; the second one, with the bound $0.6339$ of (T3), is $0.1816$.
\item \emph{$\lambda$ contains $\Omega$ and $\kappa=1$.} Here $c=0.6339$ by (T3). For $\Lout$ only $\psi$ with $N(\psi)\le2$ occur. The exceptional bound $0.4999$ of $(1^{11}|1)$ belongs to characters with $N(\psi)\ge5$, and $(11|1)$ does not occur in $\lambda$. So the bounds are $0.622$ in general, $0.698$ for $\psi=\zero$, and those of (T2) for the other paired $\psi$, for the special $\lambda$ too. Since the characters of $\Omega$ are paired, the bound for $M_\lambda$ is $0.7015$. In this way \eqref{eq:sum} holds for most shapes. For $(20,4)$ and $(20,2,2)$, and for $(22,2)$ itself and its transpose, we use the criterion with the matrices $M_\chi$ of order $252$ from Section~\ref{sec:case3}, with $x=0.75$ and the table in (T3) for the paired $\psi$: the largest value is $0.8365$, for $(22,2)$. For the remaining $11$ shapes, among them $(18,6)$ and $(12,12)$, we average two inequalities as follows.
\end{itemize}

Let $\tilde c=0.7015$ and let $\Pi_{\mathrm{pair}}$ be the sum of $P_\chi^\lambda$ over the paired $\chi$. Then
\[
  L+\tilde cQ_1\ge B_1:=c+(\tilde c-c)\Pi_{\mathrm{pair}}+\Lout .
\]
$B_1$ commutes with $Q_2$ and equals $\tilde c$ on its range, because the characters of $T_\lambda$ are paired. Let $x\le y<c+\ell$, where $\Lout\ge\ell$ on the complement of the range of $Q_2$, and let $b=\frac{\tilde c}cM_\mu(c,\ell,y)<1$, with polynomials that satisfy $q(6)\ge0$. Take any $e>0$ with $e\ge\frac{\tilde c\,p}{1-b}$ and put $a=y-\tilde c+e$. Then
\[
  \tilde c\,\bigl\|Q_1(B_1+aQ_2-y)^{-1}Q_1\bigr\|\le\frac{\tilde c\,p}e+b\le1,
\]
so $L+aQ_2\ge y$. In the same way $L+a'Q_1\ge y'$, with $0.622$ and $0.698$ in place of $c$ and $\tilde c$. We may replace $a$, $a'$ by $\max(a,0)$, $\max(a',0)$. For $0\le t\le1$ it follows that
\[
  L\ge ty+(1-t)y'-\bigl\|taQ_2+(1-t)a'Q_1\bigr\|,\qquad\|AQ_2+BQ_1\|\le\tfrac{A+B}2+\sqrt{\tfrac{(A-B)^2}4+ABp}\quad(A,B\ge0),
\]
and $y,y',t$ are chosen by the program. The smallest value is $0.7542$, for $(12,12)$ and its transpose.

\emph{One orbit.} Let $\dim\lambda=1$. As in Section~\ref{sec:case4} the symmetries allow us to exchange the roles of $\lambda$ and $\mu$. So now $\mu=(24)$, and $\lambda$ is a shape that occurs in $\nu\otimes\tilde\nu$. We use the argument of Appendix~\ref{app:iv} for all $1{,}573$ shapes $\lambda$ with the face norms listed there; for each $\lambda$ we take the largest norm among the representations of $S_{16}$ that occur in it. It gives $L\ge0.72$, if for three shapes we use the direct bounds
\begin{equation}\label{eq:lam18}
  \Lambda\le4.20\text{ for }(18,6),\qquad\Lambda\le4.35\text{ for }(18,4,2)\text{ and }(18,2,2,2).
\end{equation}
It gives $L\ge0.75$ for all but the $7$ shapes $(18,6)$, $(18,4,2)$, $(18,2,2,2)$, $(16,8)$, $(16,6,2)$, $(16,4,4)$, $(16,4,2,2)$, and these have more than four boxes outside the first row and more than four outside the first column. Let $\nu$ have at most two boxes outside the first row. Then $\nu$ occurs in the functions on ordered pairs of letters, $\nu\otimes\nu$ in the functions on two such pairs, and so every constituent of it in the functions on ordered quadruples of distinct letters; hence it has at most four boxes outside the first row. With signs the same holds for $\nu'$ and for first columns. So the $7$ shapes do not occur if $\ell=0.75$ is claimed.

\emph{Proof of \eqref{eq:lam18}.} Let $r_1\ge\dots\ge r_k$ be the rows of $\lambda$ and consider the functions on words of length $24$ with $r_i$ letters $i$. Let $R_i$ be the operator that changes one letter $i$ into $i-1$, summed over its positions. The common kernel of $R_2,\dots,R_k$ is the irreducible representation $\lambda$. So $\mathcal C=\sum R_i^*R_i\ge0$ vanishes on $\lambda$. Both $\mathcal C$ and the operators of the slices act on functions of words, and we restrict to the image of $P_0$, which has a basis of normalized indicators of the orbits of six $4$-cycles. There a Cholesky factorization shows $\Lambda_0+\mathcal C-P_0\sum_FE_FP_0>0$ for the numbers $\Lambda_0$ in \eqref{eq:lam18}. For $(18,2,2,2)$ the letters $2,3,4$ have equal multiplicities. Exchanging two of them acts on the copy of $\lambda$ by $(-1)^2=1$, and the operators that change one of them into another one vanish on it. So we may pass to unordered triples of pairs and use all these operators in $\mathcal C$. The orders are $1016$, $11{,}220$ and $10{,}120$.\qed

\section{One orbit: details}\label{app:iv}
We complete Section~\ref{sec:case4}. Here $\mu=(24)$, $\dim\lambda>1$ and $L\ge(1-P_0)+\Lout$, and we need $6-\Lambda\ge X(\ell,m_0)$ with $\Lambda=\|P_0\sum_FE_FP_0\|$.

\emph{One face.} If $\dim\kappa>1$, the face $F$ acts on corners and wings together, and $E_F=\sum_jE_F^{\kappa,j}\otimes E_F^{\lambda,-j}$ with the projections onto the eigenspaces for $i^j$. So for the norm we need the projections $E_F^j$ of the wing part for all four $j$. A face $F$ contains two wings of each of the four perpendicular inner slices. So $\|P_0E_F^jP_0\|$ is at most the norm of $\mathcal KE_F^j\mathcal K$, where $\mathcal K$ projects onto the invariants of these four $4$-cycles on $16$ points. Let $r$ be the largest of the four norms. The norm can only increase if $\mathcal K$ is replaced by the projection onto the invariants of three of the cycles; then only the two points of the fourth cycle that $F$ moves matter, and we have a problem on $14$ points with smaller matrices. \emph{Computer:} $r\le0.64$ on every irreducible representation of $S_{16}$ other than the trivial one, $r\le0.573$ on those with two rows, $r\le0.5001$ on $(15,1)$, and $r\le0.63$ on those that have at most $8$ boxes outside the first row.

\emph{The eigenvectors with eigenvalue $\frac12$.} Let $f$ be an eigenvector of $L^\zero(11|1)$ with eigenvalue $\frac12$. We claim that $P_0$ vanishes on the part of $\lambda$ that corresponds to $f$ in the constituents $(11|1)$. The elements $z_a\in H_0$ from the proof of Lemma~\ref{lem:lines}, now for the inner slices and the wings, act trivially on the range of $P_0$. So the average $A_a$ over the powers of $z_a$ satisfies $P_0=P_0A_xA_yA_z$. The representation $(11|1)$ consists of the functions on the $24$ stickers of the edges that change sign under flips. An exact computation with $12\times12$ matrices shows that the eigenspace of $L^\zero$ for $\frac12$ has dimension $2$ and that $A_xA_yA_z$ vanishes on it; the other eigenvalues are at least $1$. This proves the claim. For $\kappa=\sgn$ we need the same for $L^\two(1^{11}|1)\cong L^\zero(11|1)$. Here $P_0$ vanishes on the whole constituent $(1^{11}|1)$: $z_a$ acts on it as $-z_a$ acts on $(11|1)$, and no nonzero vector of $(11|1)$ satisfies $z_x=z_y=z_z=-1$, because $(11|1)$ is the sum of three spaces of functions, each supported on the four edges moved by one of the $z_a$ and fixed by the other two. So the vectors with the eigenvalue $\frac12$ that come from $(11|1)$ for $L^\zero$, and from $(1^{11}|1)$ for $L^\two$, are orthogonal to the range of $P_0$. We may therefore use the next eigenvalue, and the bounds $0.698$ of (T1$'$) and $0.622$ of (T1) hold on the vectors involved.

\emph{The first row of $\lambda$ has at most $15$ boxes.} The trivial representation of $S_{16}$ does not occur in $\lambda$, so $\Lambda\le6\cdot0.64=3.84$, and $6-\Lambda\ge2.16$.
If $\dim\kappa>1$, then $\ell=0.4999$ by Theorem~\ref{thm:three}, and $X=1.7436$ is needed.
If $\kappa=\sgn$, then $\Lout=L^\two$ vanishes only on vectors $\Omega^-$. They have only antipaired characters, so $P_0\Omega^-=0$, and again $1.7436$ is enough.
If $\kappa$ is trivial and $\lambda$ does not contain $\Omega$, the same holds.
If $\lambda$ contains $\Omega$, then $\ell=0.698$ for the other constituents, the overlap is $m_0=p_0(\lambda)\le0.0881$, with the maximum $0.08804$ at $(12,12)$, and $X(0.698,0.0881)<1.912$ is needed.

\emph{The first row of $\lambda$ has at least $16$ boxes.} For an axis $a$ let $U_a$ be the projection onto the invariants of the group $S_{16}$ that permutes the $16$ wings touched by the two outer slices of this axis. The trivial representation of $S_{16}$ contributes at most $1$ to the norm of a face and the others at most $r$. So $\Lambda\le6r+(2-2r)\|\sum_aU_a\|$. Let $A'_a$ be the average over the group $S_8$ of the $8$ wings of the two inner slices at $a$ and $\bar a$. These are the wings that the outer slices of axis $a$ do not touch. For $a\ne b$ the group $S_8$ for $a$ is contained in the group $S_{16}$ for $b$, so $U_aU_b=(U_aA'_a)(A'_bU_b)$, and $U_aA'_a$ projects onto the invariants of $S_{16}\times S_8$. They exist only for $\lambda=(24-k,k)$, $k\le8$, and form a line there. Such a line is spanned by a function of the $8$-subset that is fixed; for two axes these subsets are disjoint, and the lines have the cosine $c_k=(-1)^k\binom8k/\binom{16}k$, the normalized eigenvalue of the graph of disjoint $8$-subsets of $24$ letters. So
\[
  \Bigl\|\sum_aU_a\Bigr\|\le1\ \text{ for at least three rows},\qquad\Bigl\|\sum_aU_a\Bigr\|=\max\{1,1+2c_k,1-c_k\}\ \text{ for }(24-k,k).
\]
If $\kappa$ is trivial, $\ell=0.622$ by the remark on the eigenvectors with eigenvalue $\frac12$. If $\kappa=\sgn$, this holds because $(1^{11}|1)$ does not occur in such $\lambda$, and $\Omega^-$ contributes nothing as before. So $6-\Lambda\ge1.0962$ is enough if $\kappa=\sgn$ or if $\lambda$ does not contain $\Omega$; here $6-\Lambda\ge1.25$. If $\kappa$ is trivial and $\lambda$ contains $\Omega$, the shapes $(22,2)$, $(20,4)$, $(20,2,2)$, of dimension $252$, $8602$ and $17{,}480$, are treated by direct matrices, which give $L\ge0.9$, and the others by the general estimate with the norms above; for them $p_0(\lambda)\le0.0586$, and $X(0.698,0.0586)<1.504$.
If $\dim\kappa>1$, then $\ell=0.55$ by Proposition~\ref{prop:corner}, and we need $\Lambda\le4.5221$. The estimate $\Lambda\le6r+(2-2r)\|\sum_aU_a\|$ gives $4.5003$ for $(23,1)$, with $r=0.5001$ and the norm $\frac32$; $4.378$ for $(21,3)$, with $r=0.573$ and the norm $1.1$; and at most $2+4\cdot0.63=4.52$ for the others, except for $(22,2)$. There $r=0.573$ and the norm is $\frac{22}{15}$, so $\Lambda\le4.691$, but $\ell=0.59$ and $X=1.2658$.\qed

\end{document}

%% file: fig_e1.tex
\begin{tikzpicture}[x=6mm,y=6mm]
\footnotesize
\begin{scope}[shift={(0,-4.3)},x={(4.1mm,-1.55mm)},y={(2.6mm,2.0mm)},z={(0mm,4.4mm)}]
  \fill[black!34] (0,0,5)--(6,0,5)--(6,6,5)--(6,6,6)--(0,6,6)--(0,0,6)--cycle;
  \fill[black!20] (0,0,4)--(6,0,4)--(6,6,4)--(6,6,5)--(6,0,5)--(0,0,5)--cycle;
  \fill[black!9] (0,0,3)--(6,0,3)--(6,6,3)--(6,6,4)--(6,0,4)--(0,0,4)--cycle;
  \foreach \i in {0,...,6} {\draw[black!65,thin] (\i,0,0)--(\i,0,6)--(\i,6,6); \draw[black!65,thin] (0,0,\i)--(6,0,\i)--(6,6,\i); \draw[black!65,thin] (6,\i,0)--(6,\i,6)--(0,\i,6);}
  \foreach \z/\t in {5.5/{depth 1, outer slice},4.5/{depth 2},3.5/{depth 3},2.5/{depth 3},1.5/{depth 2},0.5/{depth 1, outer slice}} {\node[anchor=west] at (6.1,6,\z) {\t};}
  \node[anchor=south] at (1.6,6,6.2) {side $a$}; \node[anchor=north] at (2.2,0,-0.5) {side $\bar a$};
\end{scope}
\begin{scope}[shift={(15.2,0.1)}]
  \foreach \r/\row in {0/{c,2,3,3,2,c},1/{2,22,23,32,22,2},2/{3,32,33,33,23,3},3/{3,23,33,33,32,3},4/{2,22,32,23,22,2},5/{c,2,3,3,2,c}}{
    \foreach \k [count=\c from 0] in \row {\def\s{white}\def\t{$w_{\k}$}
      \ifnum\r>0 \ifnum\r<5 \ifnum\c>0 \ifnum\c<5 \def\t{$\k$}\fi\fi\fi\fi
      \edef\kk{\k}\def\a{23}\def\b{32}\def\q{c}\ifx\kk\q\def\s{black!34}\def\t{c}\fi\ifx\kk\a\def\s{black!22}\fi\ifx\kk\b\def\s{black!9}\fi
      \filldraw[fill=\s,draw=black!60] (\c,-\r) rectangle +(1,-1); \node at (\c+0.5,-\r-0.5) {\t};}}
  \foreach \d [count=\c from 0] in {1,2,3,3,2,1} {\node at (\c+0.5,0.42) {$\d$}; \node at (-0.42,-\c-0.5) {$\d$};}
  \node[anchor=west] at (-0.8,1.15) {depth of the slice};
\end{scope}
\end{tikzpicture}

%% file: fig_e6.tex
\begin{tikzpicture}[x=1mm,y=1mm]
\footnotesize
\draw[black!18] (0,15.00)--(105,15.00); \node[anchor=east] at (-1,15.00) {$0.05$};
\draw[black!18] (0,30.00)--(105,30.00); \node[anchor=east] at (-1,30.00) {$0.10$};
\draw[black!18] (0,45.00)--(105,45.00); \node[anchor=east] at (-1,45.00) {$0.15$};
\draw[black!70] (0,0)--(105,0) (0,0)--(0,57);
\draw[black!70] (0.00,0)--(0.00,-1); \node[anchor=north] at (0.00,-1) {$0$};
\draw[black!70] (21.00,0)--(21.00,-1); \node[anchor=north] at (21.00,-1) {$0.2$};
\draw[black!70] (42.00,0)--(42.00,-1); \node[anchor=north] at (42.00,-1) {$0.4$};
\draw[black!70] (63.00,0)--(63.00,-1); \node[anchor=north] at (63.00,-1) {$0.6$};
\draw[black!70] (84.00,0)--(84.00,-1); \node[anchor=north] at (84.00,-1) {$0.8$};
\draw[black!70] (105.00,0)--(105.00,-1); \node[anchor=north] at (105.00,-1) {$1$};
\draw[black!50,densely dashed] (0.00,50.91) -- (0.54,50.95) -- (1.07,50.98) -- (1.61,51.00) -- (2.14,51.03) -- (2.68,51.05) -- (3.22,51.06) -- (3.75,51.08) -- (4.29,51.09) -- (4.82,51.10) -- (5.36,51.10) -- (5.90,51.10) -- (6.43,51.10) -- (6.97,51.10) -- (7.50,51.09) -- (8.04,51.08) -- (8.58,51.07) -- (9.11,51.05) -- (9.65,51.03) -- (10.18,51.01) -- (10.72,50.98) -- (11.26,50.95) -- (11.79,50.92) -- (12.33,50.89) -- (12.86,50.85) -- (13.40,50.81) -- (13.94,50.76) -- (14.47,50.71) -- (15.01,50.66) -- (15.54,50.61) -- (16.08,50.55) -- (16.62,50.49) -- (17.15,50.43) -- (17.69,50.36) -- (18.22,50.29) -- (18.76,50.22) -- (19.30,50.14) -- (19.83,50.06) -- (20.37,49.98) -- (20.90,49.89) -- (21.44,49.80) -- (21.98,49.71) -- (22.51,49.61) -- (23.05,49.51) -- (23.58,49.41) -- (24.12,49.31) -- (24.66,49.20) -- (25.19,49.09) -- (25.73,48.97) -- (26.26,48.85) -- (26.80,48.73) -- (27.34,48.61) -- (27.87,48.48) -- (28.41,48.35) -- (28.94,48.22) -- (29.48,48.08) -- (30.02,47.94) -- (30.55,47.80) -- (31.09,47.65) -- (31.62,47.50) -- (32.16,47.35);
\draw[black!50,densely dashed] (32.16,47.35) -- (33.37,47.61) -- (34.59,47.86) -- (35.80,48.11) -- (37.02,48.34) -- (38.23,48.56) -- (39.44,48.77) -- (40.66,48.97) -- (41.87,49.15) -- (43.09,49.32) -- (44.30,49.47) -- (45.51,49.61) -- (46.73,49.73) -- (47.94,49.83) -- (49.16,49.90) -- (50.37,49.96) -- (51.58,49.99) -- (52.80,50.00) -- (54.01,49.98) -- (55.23,49.93) -- (56.44,49.85) -- (57.65,49.73) -- (58.87,49.58) -- (60.08,49.39) -- (61.30,49.17) -- (62.51,48.89) -- (63.72,48.57) -- (64.94,48.20) -- (66.15,47.78) -- (67.37,47.31) -- (68.58,46.77) -- (69.79,46.17) -- (71.01,45.51) -- (72.22,44.79) -- (73.44,43.99) -- (74.65,43.12) -- (75.86,42.18) -- (77.08,41.17) -- (78.29,40.08) -- (79.51,38.91) -- (80.72,37.67) -- (81.93,36.35) -- (83.15,34.96) -- (84.36,33.50) -- (85.58,31.97) -- (86.79,30.37) -- (88.00,28.70) -- (89.22,26.97) -- (90.43,25.18) -- (91.65,23.33) -- (92.86,21.42) -- (94.07,19.47) -- (95.29,17.46) -- (96.50,15.41) -- (97.72,13.32) -- (98.93,11.19) -- (100.14,9.01) -- (101.36,6.81) -- (102.57,4.57) -- (103.79,2.30) -- (105.00,0.00);
\draw[very thick] (0.00,38.20) -- (0.54,38.37) -- (1.07,38.54) -- (1.61,38.72) -- (2.14,38.89) -- (2.68,39.06) -- (3.22,39.23) -- (3.75,39.41) -- (4.29,39.58) -- (4.82,39.75) -- (5.36,39.92) -- (5.90,40.08) -- (6.43,40.25) -- (6.97,40.42) -- (7.50,40.59) -- (8.04,40.75) -- (8.58,40.92) -- (9.11,41.09) -- (9.65,41.25) -- (10.18,41.41) -- (10.72,41.58) -- (11.26,41.74) -- (11.79,41.90) -- (12.33,42.06) -- (12.86,42.22) -- (13.40,42.38) -- (13.94,42.54) -- (14.47,42.70) -- (15.01,42.86) -- (15.54,43.02) -- (16.08,43.17) -- (16.62,43.33) -- (17.15,43.48) -- (17.69,43.63) -- (18.22,43.79) -- (18.76,43.94) -- (19.30,44.09) -- (19.83,44.24) -- (20.37,44.39) -- (20.90,44.53) -- (21.44,44.68) -- (21.98,44.83) -- (22.51,44.97) -- (23.05,45.11) -- (23.58,45.25) -- (24.12,45.40) -- (24.66,45.54) -- (25.19,45.67) -- (25.73,45.81) -- (26.26,45.95) -- (26.80,46.08) -- (27.34,46.21) -- (27.87,46.35) -- (28.41,46.48) -- (28.94,46.61) -- (29.48,46.73) -- (30.02,46.86) -- (30.55,46.98) -- (31.09,47.11) -- (31.62,47.23) -- (32.16,47.35) -- (32.16,47.35) -- (33.37,46.99) -- (34.59,46.61) -- (35.80,46.22) -- (37.02,45.81) -- (38.23,45.39) -- (39.44,44.95) -- (40.66,44.50) -- (41.87,44.02) -- (43.09,43.54) -- (44.30,43.03) -- (45.51,42.52) -- (46.73,41.98) -- (47.94,41.43) -- (49.16,40.86) -- (50.37,40.28) -- (51.58,39.69) -- (52.80,39.07) -- (54.01,38.45) -- (55.23,37.80) -- (56.44,37.15) -- (57.65,36.47) -- (58.87,35.79) -- (60.08,35.09) -- (61.30,34.37) -- (62.51,33.64) -- (63.72,32.89) -- (64.94,32.13) -- (66.15,31.36) -- (67.37,30.57) -- (68.58,29.77) -- (69.79,28.96) -- (71.01,28.13) -- (72.22,27.29) -- (73.44,26.43) -- (74.65,25.57) -- (75.86,24.68) -- (77.08,23.79) -- (78.29,22.88) -- (79.51,21.96) -- (80.72,21.03) -- (81.93,20.09) -- (83.15,19.13) -- (84.36,18.16) -- (85.58,17.18) -- (86.79,16.19) -- (88.00,15.19) -- (89.22,14.17) -- (90.43,13.15) -- (91.65,12.11) -- (92.86,11.06) -- (94.07,10.00) -- (95.29,8.93) -- (96.50,7.85) -- (97.72,6.76) -- (98.93,5.66) -- (100.14,4.55) -- (101.36,3.43) -- (102.57,2.29) -- (103.79,1.15) -- (105.00,-0.00);
\draw[black!65,thick,dotted] (32.16,47.35)--(32.16,0) (35.00,46.48)--(35.00,0);
\draw[black!65,thick,dotted] (32.16,0)--(32.16,-5) (35.00,0)--(35.00,-5);
\node[anchor=north east,inner xsep=0pt] at (33.1,-4.6) {$0.306$}; \node[anchor=north west,inner xsep=0pt] at (34.3,-4.6) {$\frac13$};
\fill (0,38.20) circle (0.9) (32.16,47.35) circle (0.9) (35.00,46.48) circle (0.9);
\node[anchor=north west,align=left,fill=white,inner sep=1pt] at (1.5,36.4) {$0.1273$\\(quarter turns only)};
\node[anchor=south] at (32.16,49.8) {$0.1578$ (best)};
\node[anchor=north west,align=left,inner sep=1pt] at (36.6,28.2) {$0.1549$\\(all turns equally likely)};
\node[anchor=west] at (73.2,48.0) {$\gamma_B$}; \node[anchor=west] at (1,54.11) {$\gamma_A$};
\node[anchor=north] at (62,-6) {probability $h$ of a half turn}; \node[rotate=90,anchor=south] at (-10,27) {spectral gap};
\end{tikzpicture}

%% file: fig_e2.tex
\begin{tikzpicture}[x=6mm,y=6mm]
\footnotesize
\newcommand{\face}[4]{% #1 shift, #2 size, #3 rows, #4 depth classes
  \begin{scope}[shift={(#1,0)}]
  \foreach \r/\row in {#3} {\foreach \k [count=\c from 0] in \row {\def\s{white}\if\k C\def\s{black!34}\fi\if\k W\def\s{black!13}\fi
    \filldraw[fill=\s,draw=black!35] (\c,-\r) rectangle +(1,-1); \node at (\c+0.5,-\r-0.5) {\k};}}
  \foreach \d [count=\c from 0] in {#4} {\node at (\c+0.5,0.42) {$\d$}; \node at (-0.42,-\c-0.5) {$\d$};}
  \draw[very thick] (0,0) rectangle (#2,-#2);
  \end{scope}}
\face{0}{6}{0/{C,W,W,W,W,C},1/{W,Z,Z,Z,Z,W},2/{W,Z,Z,Z,Z,W},3/{W,Z,Z,Z,Z,W},4/{W,Z,Z,Z,Z,W},5/{C,W,W,W,W,C}}{1,2,2,2,2,1}
\foreach \i in {1,3,5} {\draw[very thick] (\i,0)--(\i,-6) (0,-\i)--(6,-\i);}
\face{8.4}{6}{0/{C,W,C,C,W,C},1/{W,Z,W,W,Z,W},2/{C,W,C,C,W,C},3/{C,W,C,C,W,C},4/{W,Z,W,W,Z,W},5/{C,W,C,C,W,C}}{1,2,1,1,2,1}
\foreach \i in {1,...,5} {\draw[very thick] (8.4+\i,0)--(8.4+\i,-6) (8.4,-\i)--(14.4,-\i);}
\begin{scope}[shift={(0,-1)}]
\face{16.8}{4}{0/{C,W,W,C},1/{W,Z,Z,W},2/{W,Z,Z,W},3/{C,W,W,C}}{1,2,2,1}
\foreach \i in {1,2,3} {\draw[very thick] (16.8+\i,0)--(16.8+\i,-4) (16.8,-\i)--(20.8,-\i);}
\end{scope}
\node at (3,-6.6) {(a) depths $2$ and $3$ glued}; \node at (11.4,-6.6) {(b) depths $1$ and $3$ glued}; \node at (18.8,-6.6) {(c) the $4\times4\times4$ cube};
\end{tikzpicture}

%% file: fig_e3.tex
\begin{tikzpicture}[x=8.5mm,y=8.5mm]
\footnotesize
\newcommand{\six}[1]{\begin{scope}[yshift=#1]
  \fill[black!34] (1,0) rectangle (2,0.8) (4,0) rectangle (5,0.8); \fill[black!13] (2,0) rectangle (4,0.8);
  \foreach \i in {0,...,5} {\draw[black!65] (\i,0) rectangle +(1,0.8);}
  \foreach \d [count=\i from 0] in {1,2,3,3,2,1} {\node at (\i+0.5,0.4) {$\d$};}
\end{scope}}
\newcommand{\arc}[4]{\draw[thick] (#1+0.5,#3+0.8) -- (#1+0.5,#3+0.8+#4) -- (#2+0.5,#3+0.8+#4) -- (#2+0.5,#3+0.8); \fill (#1+0.5,#3+0.8) circle (1.1pt) (#2+0.5,#3+0.8) circle (1.1pt);}
\six{0mm}\six{-17mm}
\arc{1}{2}{0}{0.25}\arc{3}{4}{0}{0.25}
\arc{1}{3}{-2}{0.45}\arc{2}{4}{-2}{0.25}
\node[anchor=west] at (6.35,0.4) {first gluing: $2$ and $3$ on the same side}; \node[anchor=west] at (6.35,-1.6) {second gluing: $2$ and $3$ on opposite sides};
\node at (0.5,1.35) {side $a$}; \node at (5.5,1.35) {side $\bar a$};
\end{tikzpicture}

%% file: fig_e5.tex
\begin{tikzpicture}[x=1mm,y=1mm,b/.style={draw,align=flush center,inner sep=1mm,minimum height=10mm,font=\scriptsize},e/.style={b,fill=black!11},f/.style={b,fill=black!30},l/.style={b,dashed}]
\node[b,font=\footnotesize,minimum height=7mm] (T) at (75,0) {Theorem~\ref{thm:even}: all even $n$};
\node[f,text width=25mm] (a) at (13,-18) {corners, $n=2$:\\ Prop.~\ref{prop:corners}};
\node[b,text width=27mm] (b) at (50,-18) {$n=4$:\\ Theorem~\ref{thm:four}};
\node[b,text width=33mm] (c) at (91,-18) {$n\ge6$, all but one family:\\ gluing, Prop.~\ref{prop:reduce}$^{\mathrm L}$};
\node[b,text width=31mm] (d) at (131,-18) {$n\ge6$, the last family:\\ two gluings, Sect.~\ref{sec:mirror}$^{\mathrm L}$};
\foreach \x in {a,b,c,d} {\draw[->] (\x.north)--(T);} \draw[->] (b)--(c); \draw[->] (a)--(b);
\node[b,text width=17mm] (c1) at (9,-41) {no line:\\ Sect.~\ref{sec:case1}}; \node[e,text width=20mm] (c2) at (32.5,-41) {one side: Sect.~\ref{sec:case2}, Prop.~\ref{prop:moment}};
\node[e,text width=20mm] (c3) at (59,-41) {both sides: Sect.~\ref{sec:case3}, Prop.~\ref{prop:both}}; \node[f,text width=20mm] (c4) at (85.5,-41) {one orbit: Sect.~\ref{sec:case4}, App.~\ref{app:iv}};
\foreach \x in {c1,c2,c3,c4} {\draw[->] (\x.north)--(b);}
\node[f,text width=18mm] (d1) at (117,-41) {$4\times4\times4$ cube: Prop.~\ref{prop:A}}; \node[e,text width=18mm] (d2) at (141,-41) {moments: Prop.~\ref{prop:B}$^{\mathrm L}$};
\draw[->] (d1)--(d); \draw[->] (d2)--(d);
\node[l,text width=21mm] (r1) at (14,-66) {whole group:\\ Theorem~\ref{thm:three}}; \node[f,text width=19mm] (r2) at (42,-66) {edges:\\ Prop.~\ref{prop:edge}}; \node[b,text width=21mm] (r3) at (70,-66) {corners, $\frac3{14}$:\\ Lemma~\ref{lem:seven}}; \node[f,text width=24mm] (r4) at (101,-66) {corners and edges:\\ Prop.~\ref{prop:corner}}; \node[e,text width=22mm] (r5) at (133,-66) {lines, weights:\\ Lemma~\ref{lem:lines}};
\draw[black!60] (-1,-75) rectangle (149,-56.5); \node[fill=white,font=\scriptsize,inner sep=1mm] at (118,-56.5) {facts about the $3\times3\times3$ cube};
\draw[black!45] (-2,-48.7) rectangle (98,-33.3); \draw[->] (47,-56.5)--(47,-48.7); \draw[->] (117,-54.8)--(117,-48.5);
\end{tikzpicture}

%% file: fig_e4.tex
\begin{tikzpicture}[x={(7.0mm,-2.6mm)},y={(4.4mm,3.4mm)},z={(0mm,7.4mm)}]
\footnotesize
\begin{scope}
  \fill[black!16] (2,0,0)--(3,0,0)--(3,0,4)--(3,4,4)--(2,4,4)--(2,0,4)--cycle;
  \foreach \i in {0,...,4} {\draw[black!65,thin] (\i,0,0)--(\i,0,4)--(\i,4,4); \draw[black!65,thin] (0,0,\i)--(4,0,\i)--(4,4,\i); \draw[black!65,thin] (4,\i,0)--(4,\i,4)--(0,\i,4);}
  \foreach \p/\t in {{(2.5,1.5,4)}/1,{(2.5,2.5,4)}/2,{(2.5,0,2.5)}/3,{(2.5,0,1.5)}/4} {\node[circle,draw,fill=white,inner sep=0.8pt] at \p {\t};}
  \foreach \p in {{(2.5,0.5,4)},{(2.5,3.5,4)},{(2.5,0,0.5)}} {\node[draw,fill=black!60,inner sep=1.5pt] at \p {};}
\end{scope}
\begin{scope}[shift={(8.6,3.9,1.1)},x={(8.2mm,-3.0mm)},y={(5.2mm,4.0mm)},z={(0mm,8.6mm)}]
  \fill[black!16] (2,0,0)--(3,0,0)--(3,3,0)--(3,3,3)--(2,3,3)--(2,0,3)--cycle;
  \foreach \i in {0,...,3} {\draw[black!65,thin] (\i,0,0)--(\i,0,3)--(\i,3,3); \draw[black!65,thin] (0,0,\i)--(3,0,\i)--(3,3,\i); \draw[black!65,thin] (3,\i,0)--(3,\i,3)--(0,\i,3);}
  \foreach \p/\t in {{(2.5,0,1.5)}/1,{(3,2.5,1.5)}/2,{(3,1.5,2.5)}/3} {\node[circle,draw,fill=white,inner sep=0.8pt] at \p {\t};}
  \node[circle,draw,fill=white,inner sep=0.8pt] (v) at (3.35,1.9,-1.0) {4}; \draw[->,thin] (v)--(3,1.5,-0.04);
\end{scope}
\node[anchor=north,align=center] at (2.6,0,-1.25) {an inner slice of the $4\times4\times4$ cube:\\$8$ centres (circles), $4$ wings (squares)};
\node[anchor=north,align=center] at (11.8,0,1.94) {a face of the $3\times3\times3$ cube:\\$8$ edge stickers};
\end{tikzpicture}

%% file: even.bbl
\begin{thebibliography}{99}

\bibitem{Higham02}
N.~J.~Higham, \emph{Accuracy and Stability of Numerical Algorithms}, 2nd ed., SIAM, 2002.

\bibitem{Hough26}
B.~Hough, \emph{Cut-off for the $n\times n\times n$ Rubik's cube walk}, preprint, arXiv:2612.35427, 2026.

\bibitem{JamesKerber81}
G.~James and A.~Kerber, \emph{The Representation Theory of the Symmetric Group}, Encyclopedia of Mathematics and its Applications \textbf{16}, Addison-Wesley, 1981.

\bibitem{LeanRepo}
S.~M.~Phal and Gemini (Google DeepMind), \emph{Spectral gap closure, group structure, and logarithmic Sobolev decay of the generalized Rubik's Cube}, paper and Lean~4 repository
\href{https://github.com/shubhamphal/mathoverflow-438553}{github.com/shubhamphal/mathoverflow-438553}, commit \texttt{f8d8a36d}, 5 December 2026.

\bibitem{Long27}
C.~D.~Long, \emph{Uniform slice turns mix the ordinary Rubik's Cube at the diameter scale}, preprint, \href{https://hexagonmath.org/abs/2701.01847}{Hexagon:2701.01847}, January 2027.

\bibitem{Mac95}
I.~G.~Macdonald, \emph{Symmetric Functions and Hall Polynomials}, 2nd ed., Oxford University Press, 1995.

\bibitem{Pod27}
D.~Poddubny, \emph{The spectral gap of the face-turn random walk on the Rubik's Cube group is $1/9$: an independent proof with a Lean formalization}, preprint, \href{https://doi.org/10.5281/zenodo.25883716}{doi:10.5281/zenodo.25883716}, January 2027.

\bibitem{Pod27b}
D.~Poddubny, \emph{Spectral gaps of Rubik's Cube walks: weighted half turns and the $n\times n\times n$ cube}, preprint, \href{https://hexagonmath.org/abs/2701.02076}{Hexagon:2701.02076}, \href{https://doi.org/10.5281/zenodo.25910735}{doi:10.5281/zenodo.25910735}, January 2027.

\bibitem{Pod27d}
D.~Poddubny, \emph{The exact spectral gap of the $n\times n\times n$ Rubik's Cube walk for odd $n$}, preprint, \href{https://hexagonmath.org/abs/2701.03567}{Hexagon:2701.03567}, \href{https://doi.org/10.5281/zenodo.25953754}{doi:10.5281/zenodo.25953754}, January 2027.

\bibitem{Qu26}
Y.~Qu, \emph{Rubik's Cube Scrambling: 3, 9, and 27}, preprint, arXiv:2612.50472, December 2026.

\end{thebibliography}
